%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathrsfs,microtype}
\microtypesetup{expansion=false}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Four-Selmer groups of prescribed order in sparse families of quadratic twists},pdfauthor={Meng Tong}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathscr D}
\newcommand{\cP}{\mathcal P}
\newcommand{\B}{\mathcal B}
\newcommand{\Sh}{\mathrm{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\law}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title[Four-Selmer groups of prescribed order]{Four-Selmer groups of prescribed order in sparse families of quadratic twists}
\author{Meng Tong}
\date{}
\begin{document}
\begin{abstract}
We determine the distribution of four-Selmer groups of prescribed
order in sparse families of quadratic twists. For example, take the
$2d$-twists of $y^2=x(x+p)(x+p+2)$ with $X<p\le2X$ prime,
$p+2$ squarefree and $p\equiv c\bmod8$ for fixed $c\in\{3,5\}$.
Set $h=\lfloor\sqrt{\kappa\log X}\rfloor$ for fixed
$0<\kappa\le10^{-6}$. We count pairs $(p,d)$ uniformly, with $d$
a product of $2h$ distinct primes in $(e^{80h}/2,e^{80h}]$
congruent to one modulo eight and pairwise quadratic residues.
We give a local limit theorem for the order. Conditional on order
$4^{m+1}$, uniformly for $m=h+O(\sqrt{h\log h})$, the number of
cyclic factors of order four converges in total variation to the
equal mixture of the even and odd limiting nullity laws of random
alternating matrices over $\mathbb F_2$. In particular the limiting
probability of an elementary abelian group is about $20.97\%$.
We obtain the law by varying one prime of $d$ at a time in two
blocks of the Cassels pairing. Simultaneous character sums in the
two blocks reduce to counting points in residue classes on a
quaternary quadric.
\end{abstract}
\maketitle
\section{Introduction}
Write $S_i(E)=\Sel_i(E/\Q)$ and $C_i=\Z/i\Z$. Suppose we know that
$\#S_4(E)=4^{m+1}$. A group of this order killed by four has the form
\[
 C_2^{\,2m+2-2j}\oplus C_4^j.
\]
How much does the order tell us about the number $j$ of cyclic
factors of order four? For our sparse families $j$ stays
bounded in probability even when $m$ grows. We give the limiting
probability of each group type and the asymptotic frequency of
the order on which we condition.

The distinction between two ways to specify the size is important.
For curves in our families put $r=\dim_{\F} S_2(E)-2$.
The exact sequence of Section~2 gives
\[
 \#S_4(E)=2^{r+2+j}, \qquad j\equiv r\pmod 2 .
\]
Thus prescribing $r=2m$ forces $j$ to be even, whereas prescribing
$\#S_4(E)=4^{m+1}$ fixes the sum $r+j=2m$ and allows both parities.
We will see that these two conditions give different answers even
to the question of how often $S_4(E)$ is elementary abelian.

\subsection{A family with gap two}
Fix $0<\kappa\le10^{-6}$ and $c\in\{3,5\}$. Throughout the paper put
\[
 L=\log X,\qquad h=\lfloor\sqrt{\kappa L}\rfloor,\qquad
 n=2h,\qquad Z=e^{80h},\qquad C=Z^n\le X^{0.00016}.
\]
Choose $p$ uniformly among primes in $(X,2X]$ congruent to $c$ modulo
eight for which $p+2$ is squarefree. Independently choose $d$ uniformly
among all products of $n$ distinct primes in $(Z/2,Z]$ congruent to one
modulo eight and pairwise quadratic residues of each other. We count
parameter pairs, including those with $(d,p+2)>1$. Set
\[
 E_{p,d}:\quad y^2=x(x+2dp)(x+2d(p+2)).
\]
Write $j=\dim_{\F}2S_4(E_{p,d})$. Define
\[
 D_b=\prod_{i=1}^b(1-2^{-i}),\quad F_b=\prod_{i=1}^b(1-2^{-2i}),
 \quad \rho=D_\infty/F_\infty,\quad
 \mu(j)=\frac{\rho}{2}\frac{2^{-j(j-1)/2}}{D_j}
\]
with empty products one. Put $g_h(x)=(2\pi h)^{-1/2}
\exp(-(x-2h)^2/(2h))$ and $\eps_h=(\log h)^{5/2}/\sqrt h$.
Total variation is the supremum over events.

\begin{theorem}\label{intro}
For any fixed $A_0>0$, uniformly in integers $m$ with
$|2m-2h|\le A_0\sqrt{h\log h}$, as $X\to\infty$,
\begin{align*}
 \PP(\#S_4=4^{m+1})&=2g_h(2m)(1+O(\eps_h)),\\
 \tv(\law(j\mid \#S_4=4^{m+1}),\mu)&\ll\eps_h.
\end{align*}
In particular
\[
 \PP\big(\rk E_{p,d}(\Q)=0,\quad
 \Sh(E_{p,d}/\Q)[2^\infty]\simeq C_2^{2m}\big)
 =\rho g_h(2m)(1+O(\eps_h)).
\]
The constants may depend on $\kappa,c,A_0$.
\end{theorem}
The constant $\rho$ is the limiting probability of nullity zero
for uniform alternating matrices of even size over $\mathbb F_2$
\cite[Case 2.13]{S2}. Conditioning on the group order gives equal
weight to the two limiting parity laws, only one of which allows
nullity zero. Thus the elementary abelian probability tends to
$\rho/2$, compared with $\rho$ at fixed pure two-Selmer rank $2m$.
No finiteness assumption on $\Sh$ is required. Without conditioning
on the order, a proportion tending to $\rho/2$ have rank zero and
elementary abelian two-primary Tate--Shafarevich group of dimension
$2h+O(h^{3/4})$ (Corollary~\ref{large}).

\subsection{Related results}
For a fixed curve with full rational two-torsion and no rational cyclic
four-isogeny, Smith determined the four-Selmer group law given the
two-Selmer dimension for squarefree twists under a GRH hypothesis \cite[Assumption 4.1 and Theorem 4.3]{S0}.
His subsequent unconditional results \cite[Theorem 1.5]{S1},
\cite[Theorem 2.14]{S2} describe the entire sequence of higher ranks.
We derive the prescribed-order comparison in Section~\ref{natural}.
Even at fixed $p$, the present restriction on $d$ has relative size at most
$1/n!$ up to $C$. At this height the number of prime coordinates and typical
pure rank both exceed the respective bounds in \cite[Definition 4.19 (1), (3)]{S1}.
Indeed a grid with one coordinate per prime has $2h$ coordinates,
whereas the bound in (1) there is $O((\log h)^2)$ at $H=C$.
An absolute error for all twists need not give a useful estimate
after division by the mass of our subset. The underlying curve
also varies with $p$.

For perspective, Theorem~\ref{separation} derives a different
conditional law from Smith's results. For a fixed curve $A$ as above,
sample either all nonzero integers or all nonzero squarefree integers
of absolute value at most $H$ as twist parameters. At the same
group order $4^{m+1}$, $m-j$ stays bounded in probability for
$m\le\delta_A(\log\log\log H)^{1/4}$ with $\delta_A>0$ sufficiently
small. The total variation distance between the two conditional
laws thus tends to one when $m$ grows in both ranges. This comparison
requires different heights. Already $m\sim h$ lies outside the
permitted range if one puts $H=C$.

Bartel and Morgan \cite[Theorem 1.1]{BM} determine two-Selmer rank
distributions for twists of a fixed principally polarized abelian
variety with full rational two-torsion under splitting conditions
on the twisting primes. Here the base curve varies, the primes
dividing $d$ satisfy pairwise residue conditions, and we condition
on the order of the four-Selmer group.

Li and Qiu \cite[Theorems 1.1--1.4]{LQ} use graphs for isogeny descents
with two prime parameters differing by a power of two. Here the second
linear form may have many prime factors. Wang and Zhang
\cite[Theorems 1.1 and 1.3]{WZ} give criteria and statistics for prescribed
two-primary parts in families with a fixed number of twisting primes.
Koymans and Smith \cite[Example 7.3]{KS} treat two-Selmer moments for
a related family with one moving root. For the untwisted prime parameter,
\cite{MT} studies moments of Cassels pairing kernels. The extra primes of
$d$ supply the averaging variables here. Our estimates do not specialize
to $d=1$. Even $h\ge1$ requires $X\ge\exp(10^6)$ in the stated
range of $\kappa$. The constants in the interval for $d$ and the
upper bound on $\kappa$ are sufficient for the error estimates
in Section~\ref{replace}. They are not optimized. Small twisting
primes can test local descent identities but do not sample the
asymptotic regime of Theorem~\ref{intro}.

\subsection{Idea of the proof}
In the gap-two example, two subspaces of the pure two-Selmer group
are supported on primes of $d$ at which $p$ or $p+2$ is a square.
The second subspace has extra linear constraints at the prime divisors
of $p+2$. Sections~2 and 3 describe the resulting decomposition and
give other affine families for which it holds. The internal pairings
on the two subspaces and the mixed pairing between them have different
roles. The mixed block is determined by residue data (Section~4).
We keep it fixed when replacing the two internal blocks.

Varying one prime $q$ of $d$ tests a column in each internal block.
A Fourier character can involve both columns. Bounding two separate
marginal distributions would leave precisely these characters untreated.
For a simultaneous character the relevant norm equations have the form
\[
 x^2-Ay^2=pz^2,\qquad u^2-Bv^2=(p+2)z'^2 .
\]
Here the two source indices $A,B$ use only the other primes of $d$.
The norm solutions must be chosen before $q$ varies. Eliminating $p$
after fixing the denominators gives
\[
 z^2(u^2-Bv^2)-z'^2(x^2-Ay^2)=2z^2z'^2 .
\]
This is a quadratic equation in four variables. Section~\ref{count}
gives a common main term for its compatible residue classes with
one fixed smooth weight. This equality allows the characters to
cancel before absolute values are taken.

Section~6 counts the admissible prime tuples and handles failure of
the span condition. Section~\ref{replace} uses the counting estimates
in a moment argument, keeping track of how the choice of basis depends
on $q$. Section~\ref{blocks} shows that the mixed block typically
has enough rank for the nullity of the whole pairing to follow the
usual alternating transition. Finally Section~\ref{condition} conditions
on the order. Over the range of $j$ carrying significant mass, the
probabilities of the adjacent initial ranks $2m-j$ vary slowly.
This is why both parities contribute equally.
\input{family}
\input{pairing}
\input{analytic}
\input{replacement}
\input{orders}
\input{natural}
\input{references}

\end{document}

%% file: family.tex
\section{The affine family and the statistical theorem}
Fix a nonzero odd integer $\ell$, a sign $\nu$, and a finite set $\B$ of
odd primes. Let $k$ be a nonzero even integer, possibly varying with $X$,
with $|k|\ll X$, $(k,\ell)=1$ and all odd prime factors of $\ell k$ in
$\B$. Take a set $\cP$ of distinct primes $p\asymp X$, of cardinality
$\asymp X/L$, such that $N_p=\ell p+k\asymp X$ is positive, odd and
squarefree, with prime factors $s_1<\dots<s_t$ outside $\B$. Set
$P=-\nu\ell p$, $M=\nu N_p$, $S=P+M=\nu k$.
In the definition of $d$ in Section~1 require also $(b/q)=1$ for
every $b\in\B$ and each prime $q$ in the pool. Denote the pool by
$\mathcal Q$ and the set of products by $\D$. We study
\[
 E=E_{p,d}:\quad y^2=x(x+2dP)(x-2dM)
 \qquad ((p,d)\in\cP\times\D).
\]
Probabilities are uniform on the indicated sets. Constants may depend
on the fixed data, comparison constants and fixed error exponents.
A negligible error is $O_D(L^{-D})$ for every fixed $D>0$.

\subsection{The local hypothesis}
We use the full two-descent map. For a field $K$ equal to $\Q$ or
one of its completions, represent $H^1(K,E[2])$ by triples in
$(K^\times/K^{\times 2})^3$ of product one. For a point away
from the roots and infinity the Kummer image is
\[
 (x,x+2dP,x-2dM).
\]
Indeed the three functions have divisors $2(T_i)-2(O)$ at the
corresponding two-torsion points $T_i$, and their product is $y^2$.
The associated three quadratic characters are the coordinates
obtained by the Weil pairing with the $T_i$.
At a vanishing factor use the product of the other two and at infinity
use the trivial triple. We write squareclasses multiplicatively and
read their exponents in $\F$.
The group $S_2$ consists of the rational triples in these local
images everywhere. Write $T$ for
the Kummer image of $E(\Q)[2]$ in $S_2$. On rows with $(d,pN_p)=1$, put
\[
 I=\{q\mid d:(p/q)=1\},\quad J=\{q\mid d:(N_p/q)=1\},\quad
 f_q=([s_i]_q)_{i\le t},
\]
where $q$ denotes a prime and $(-1)^{[s]_q}=(s/q)$.
Consider the condition
\begin{equation}\label{span}
 \langle f_q:q\in J\rangle=\mathbf1^\perp\subseteq\F^t .
\end{equation}
We require the following local hypothesis on every coprime row
satisfying \eqref{span}.
\begin{equation*}\tag{L}\label{full}
 S_2/T=W\oplus Y,\qquad
 \begin{aligned}
 W&=\{(A,1,A): A\mid\textstyle\prod_{q\in I}q\},\\
 Y&=\{(B,B,1): B\mid\textstyle\prod_{q\in J}q,\
                  \textstyle\sum_{q\mid B} f_q=0\}.
 \end{aligned}
\end{equation*}
Divisors are positive. Condition \eqref{full} requires that products
of the two displayed triples represent every class exactly once.
Write $r=\dim S_2-2$ on all rows. Thus $r=|I|+|J|-t+1$ on these rows.

\begin{theorem}\label{law}
Assume \eqref{full}. On every row, for large $X$,
\[
 S_4\simeq C_2^{r+2-j}\oplus C_4^j,\qquad
 0\le j=\dim 2S_4\le r,\qquad j\equiv r\pmod2 .
\]
For given $t$ draw $B_0\sim{\rm Bin}(4h,1/2)$ and put
$R=\max(0,B_0-t+1)$. Given $R$, draw $J_*$ as the nullity of a uniform
alternating matrix of size $R$ over $\F$. For every $D>0$,
\begin{equation}\label{weighted}
 \sup_{|a|,|w|,|u|\le1}
 \left|\E_{p,d}a(p)w(d)
 [u(t,r,j)-\E_t^* u(t,R,J_*)]\right|\ll_D L^{-D}.
\end{equation}
The star averages only the two draws, keeping $t=\omega(N_p)$.
All three functions may vary with $X$.
\end{theorem}

\subsection{Reading the weighted estimate}
For example, take $a,w$ to be indicators of subsets of relative
sizes $\alpha,\beta$ in $\cP,\D$. Dividing \eqref{weighted} by
$\alpha\beta$ bounds the discrepancy on their product by
$O_D(L^{-D}/(\alpha\beta))$. Thus each subset may have relative
size as small as any fixed negative power of $\log X$ while leaving
a negligible error. The comparison retains the distribution of
$t$ on the chosen prime subset. Theorem~\ref{localorder} makes
explicit what survives when one side is fixed outside an exceptional
set.

The weights have separate roles. The sum over primes of $d$ creates
the cancellation in Section~\ref{replace}. The function $a(p)$ is
chosen before this averaging and stays on the coefficient side of
H\"older's inequality. A weight $w(d)$ is allowed because we estimate
the average of the absolute discrepancy over the twisting products.
For a single prescribed $d$, division by its relative mass is in
general too expensive.

\subsection{Group structure}
The first two Kummer coordinates of the points above $-2dP,2dM$ are
\[
 (-2dP,PS),\qquad (2dM,2dS).
\]
For the first point the second coordinate is represented by
$(-2dP)(-2dS)$, explaining the factor $PS$. Since $p\asymp X$
and $d\le C$, we have $p>d$. Also $p\nmid\ell k$ and
$p\nmid N_p$ for large $X$ by the fixed prime support.
As $N_p>d$ is squarefree it has a prime divisor $s\nmid d$.
On the first coordinates the valuation maps at $p,s$ have matrix
\[
 \begin{pmatrix}v_p(-2dP)&v_p(2dM)\\
                 v_s(-2dP)&v_s(2dM)\end{pmatrix}
 \equiv\begin{pmatrix}1&0\\0&1\end{pmatrix}\pmod2.
\] Thus $\dim T=2$
even on noncoprime rows.
Write $\pi:S_4\to S_2$ for projection and $U=\pi S_4$.
The coefficient sequence gives
\[
 0\longrightarrow S_2/T\xrightarrow{i} S_4
 \xrightarrow{\pi} U\longrightarrow0 .
\]
In detail, use $0\to E[2]\to E[4]\xrightarrow{[2]} E[2]\to0$.
The connecting image of $E[2](\Q)$ is $T$. A global preimage in $H^1(\Q,E[2])$ of a
class in $\ker\pi$ satisfies all local conditions since its images in
$H^1(\Q_v,E)$ agree with those of the given class. Also $T\subset U$ by
Kummer compatibility. Multiplication by two is projection followed by
inclusion, so $2S_4\simeq U/T$. Consequently
\[
 \#S_4=2^r\#U=2^{r+2+j},\qquad \dim S_4[2]=r+2.
\]
Each $C_4$ summand contributes one dimension to $2S_4$ and each
cyclic summand contributes one to $S_4[2]$. This gives the stated type.
By \cite[Theorem 5.2]{FSS} with $m=2$, the Cassels pairing on
$S_2$ pulls back the alternating Cassels--Tate pairing of the elliptic
curve. After identifying $E^\vee$ with $E$ by the canonical
principal polarization, we apply \cite[Theorem 1.3 and Example 1.4]{MS}
to the sequence above to identify the left kernel with $U$. Since $T\subset U$, the induced alternating pairing on
$S_2/T$ has radical $U/T$. Its rank $r-j$ is even. Projecting to $\Sh$ gives
\[
 j=\rk E(\Q)+\dim 2\Sh(E/\Q)[4].
\]
Indeed the image of $U$ in $\Sh[2]$ is $2\Sh[4]$ and $U$ contains the
whole rational Kummer image. Thus $j=0$ exactly when the rank is zero
and $\Sh[2^\infty]\simeq C_2^r$, since higher two-power torsion would
give a point of order four.

\section{Verification of the local hypothesis}
In both applications take $p\equiv c\bmod8$ for one fixed $c=3$ or $5$.
\begin{enumerate}
\item Fix an odd positive $b$, take $X=b2^v$, $v\to\infty$,
$X/3<p<2X/3$, $P=p$, $M=X-p$, and require $(-2p/l)=-1$ for
each prime $l\mid b$.
\item Take $X<p\le2X$, $P=ap$, $M=-(ap+b)$ with $(a,b)=(1,2)$
or $a$ fixed positive, $a\equiv\pm1\bmod8$, all its prime factors
$3,5\bmod8$, and $b=2^{2v}$ fixed with $v\ge2$.
\end{enumerate}
Impose the squarefreeness above and use the minimal $\B$.
These choices correspond to $(\ell,k,\nu)=(-1,X,1)$ and
$(a,b,-1)$. The prime sets have the required size. The fixed
conditions select a positive fraction of reduced classes by CRT. Each
prime $l\nmid 2\ell k$ excludes one reduced class modulo $l^2$.
Truncate first at fixed $Y_0$. Even when $X$ varies in the first
family, the modulus at this stage is fixed and the number of allowed
classes is constant. The prime number theorem in progressions therefore
applies uniformly over the finitely many possible selections.
For $Y_0<l\le X^{1/5}$ Brun--Titchmarsh bounds the loss by
$O((X/L)\sum_{l>Y_0}l^{-2})$. Larger $l\ll\sqrt X$ cost
$O(\sum(X/l^2+1))=o(X/L)$. The resulting Euler product is positive.

\subsection{The odd local images}
In the following calculation we work on a coprime row satisfying
\eqref{span}. Write $(u,v')$ for the first two coordinates of a
triple, so that the third is $uv'$. At a finite prime $l$ the local
Kummer image has order $4/|2|_l$, with $|l|_l=l^{-1}$. Indeed
on a sufficiently small open subgroup the formal logarithm identifies
doubling with multiplication by two, of index $1/|2|_l$.
Passing to the finite quotient contributes the order four of the
kernel on the whole group, by the kernel-cokernel sequence for
doubling. This gives dimensions two at odd primes and three at two.

At an odd prime of distinct reductions all three valuations are even.
For $v_l(x)<0$ the three factors have the same valuation, which is
even by the product condition. For integral $x$ at most one factor
has positive valuation, so again all are even. The two unit
squareclasses in each of two coordinates already give four possible
pairs, hence exactly the local image.

Suppose instead that exactly two roots coincide modulo $l$. Away
from the double root the two corresponding factors have equal
squareclass if both are units, so the unpaired factor is square.
At the double root only the paired factors can have odd valuation,
and their valuation parities must agree. These assertions hold also
at the roots by local constancy of the Kummer map. If the colliding
roots differ by an element of valuation one, at least one paired
valuation at the node is exactly one. Thus a triple with only unit
classes must have square unpaired coordinate. Conversely the subgroup
of unit triples has index two, because a colliding torsion point
realizes the nonzero valuation pattern. The two allowed unit triples
therefore both occur. We use this converse only at depth one.

\subsection{Eliminating the moving odd primes}
At $p$ the first two factors collide, and at $s_i$ the first and
third collide. Each collision has depth one. Using the two torsion
classes as in Section~2, normalize uniquely by killing the first
valuation bits at $p,s_t$. Before imposing any condition at the old
places we can consequently write
\[
 u=u_0\prod_{i=1}^t s_i^{u_i}\prod_{q\mid d}q^{x_q},\qquad
 v'=v_0\prod_{q\mid d}q^{y_q},\qquad u_t=0 .
\]
The signed squarefree integers $u_0,v_0$ are supported at the primes
dividing $2\ell k$. In particular we have kept possible valuation
bits at primes where the collision has depth greater than one.

At $q\mid d$ all three roots coincide. The torsion classes have
valuation bits $(1,0)$ and $(1,1)$ in the first two coordinates.
They form a local basis by the size calculation. Thus a point with
bits $(x_q,y_q)$ must be the product of these classes to powers
$w_q=x_q+y_q$ and $y_q$. To compare units, divide each coordinate
by its power of $q$. The primes in $d/q$ are squares modulo $q$,
as are $-1,2$ and all primes dividing $\ell k$. The remaining unit
bits on the two torsion classes are respectively
$([p]_q,[p]_q)$ and $([N_p]_q,0)$. Hence the exact unit conditions are
\[
 f_q^t(u_i)_i=[p]_q w_q+[N_p]_q y_q,\qquad 0=[p]_q w_q .
\]
For $q\in J$ these equations force $f_q^t(u_i)_i=0$.
By \eqref{span}, $(u_i)_i$ is constant, and $u_t=0$ makes it zero.
This includes $t=1$. The two equations now say exactly that $w,y$
are supported on $I,J$, respectively.

Put $A=\prod q^{w_q}$, $B=\prod q^{y_q}$. Then
$(u,v')=(u_0AB,v_0B)$, with products in squareclasses.
At $p$ the unpaired coordinate is $u_0v_0A$.
Reciprocity gives $(q/p)=(p/q)=1$ for $q\mid A$.
At $s_i$ the unpaired coordinate is $v_0B$. Thus the remaining tests
at the moving primes are
\begin{equation}\label{oldtest}
 (u_0v_0/p)=1,\qquad
 [v_0]_{s_i}+\sum_{q\mid B}[s_i]_q=0\quad(1\le i\le t).
\end{equation}
Here $q\equiv1\bmod4$ removes the reciprocity sign.
At the primes dividing $2\ell k$, each $q\mid d$ is a local square
by the pool conditions and reciprocity, and it is positive at infinity.
Consequently we can use $d=1$ in the old local tests, by scaling
$x$ by $d$ and $y$ by a local square root of $d^3$.
We show next that they and the first test in \eqref{oldtest}
force $u_0=v_0=1$.

\subsection{The first family}
The real intervals are $[-2dp,0]$ and $[2dM,\infty)$, so
$v'$ is positive as a squareclass. At odd $l\mid b$ the second and
third factors collide and the first valuation is even. Thus
$u_0=\pm2^\alpha$ and
$v_0=2^\beta Q$ for $Q\mid\operatorname{rad}(b)$, with binary exponents.
At two the torsion point above $-2p$ and the abscissae $16,1$ on the
untwisted curve give the independent classes
\[
 (-2p,pX),\quad(1,2p),\quad(1,1+2p).
\]
In fact at $x=16,1$ the ratio of the last factor to the second
is $1-2X/(x+2p)\equiv1\bmod8$ for $v\ge3$, giving a point
since $x$ is square. At $16$ we have $(16+2p)/(2p)\equiv1\bmod8$.
The first displayed pair has odd first valuation, the second has
odd second valuation, and $1+2p\equiv7$ or $3\bmod8$ is nonsquare.
These pairs therefore exhaust the image by taking their products.
The only possible first coordinates are $1$ and $-2p$.
The latter has odd valuation and $-p$ is neither $1$ nor $-1$
modulo eight, so $u_0=1$. At any $l\mid b$
an odd valuation of $v'$ would place the point at the node,
where its first coordinate has class $-2dp$. This is nonsquare by
the chosen residue condition and contradicts $u_0=1$. Thus $Q=1$, and $(2/p)=-1$ forces $\beta=0$.

\subsection{The second family}
Here the bounded real interval is $[-2dN_p,-2dap]$ and the
unbounded one is $[0,\infty)$. The first two coordinates have equal
signs. At odd primes dividing $a$ their valuation bits coincide.
There are no other odd primes dividing $ab$. Hence
$u_0=\pm 2^\alpha U_0$, $v_0=\pm 2^\beta U_0$ with the same sign and
$U_0\mid\operatorname{rad}(a)$. The test at $p$ forces $\alpha=\beta$.
If $l\mid U_0$, reduction at the node gives third class $2b$, nonsquare
at $l$ since $b$ is a square and $(2/l)=-1$, contradicting $u_0v_0=1$ in squareclasses.
Thus $U_0=1$.
This argument allows repeated factors of $a$ because it only uses
necessity of reduction at the node for odd valuation.

For gap two the local basis at two is
\[
 (p(p+2),2p),\quad(-2p,-2p),\quad(5,5+2p)
\]
from $x=0,-2p,5$, respectively. At $x=5$ the cubic value is
$5(5+2p)(9+2p)\equiv1\bmod8$. Consider the homomorphism
$(u,v')\mapsto uv'$. On the first pair the image has odd valuation.
On the last it is the nonsquare unit $5(5+2p)\equiv3$ or $7\bmod8$.
The middle pair maps to one and is itself nontrivial. These facts
prove independence and determine the kernel. The only nontrivial diagonal class is
therefore $(-2p,-2p)$, which cannot occur as $(u_0,v_0)$.
For $16\mid b$ the first-family calculation with $ap,-b$ replacing
$p,X$ gives first class $1$ or $-2ap$. Indeed $ap\equiv3$ or
$5\bmod8$, and $1+2b/(16+2ap)\equiv1\bmod8$. Thus $-ap$ is
neither $1$ nor $-1\bmod8$. This again leaves the trivial diagonal
class.
In both families the remaining conditions on $B$ are precisely
$\sum_{q\mid B} f_q=0$ by reciprocity. The displayed representatives
satisfy all local conditions in reverse order. They are distinct
modulo torsion because the normalization at $p,s_t$ is unique and
the $q$-valuation pairs recover $w,y$. This proves \eqref{full}.

\subsection{An example with a shared prime}\label{sharedexample}
Here is a small example of the local calculation outside the
asymptotic size restrictions. In the gap-two family take $p=19$,
$N_p=21$ and $d=17\cdot89\cdot257\cdot769$. These primes are
one modulo eight, pairwise quadratic residues and prime to $pN_p$.
Though $p<d$, the two torsion classes can still be normalized at
$19,7$ because $d$ is coprime to both. The relevant bits are
\[
 \begin{array}{c|cccc}
 q&17&89&257&769\\\hline
 {[19]_q}&0&1&1&0\\
 {[3]_q} &1&1&1&0\\
 {[7]_q} &1&1&1&1
 \end{array}
\]
Thus $I=\{17,769\}$ and $J=\{17,89,257\}$. On $J$ the two
last rows impose just the one equation that the three bits of a
subset sum to zero. A basis of the pure space is
\[
 W_{17},\quad W_{769},\quad Y_{17\cdot89},\quad Y_{17\cdot257},
\]
where the subscripts denote the divisors in \eqref{full}.
In particular neither $89$ nor $257$ gives a class in $Y$ by
itself. When comparing the last two basis elements one must
allow overlap at $17$. We will also need to separate the contribution
at $17$ from that of the prime being varied.

%% file: pairing.tex
\section{Local formulas for the two blocks}\label{pair}
Use multiplicative notation for pairing values, identifying $(-1)^e$
with $e\in\F$ for matrices. Work on coprime rows satisfying \eqref{span}
and \eqref{full}. Write $W_A,Y_A$ for the respective triples.
We use Cassels' tangent formula \cite{Cas}, in the normalization of
\cite[\S3 and Theorem 5.2]{FSS}. On the intersection of quadrics
representing the first triple, omit each coordinate in turn and take a
rational tangent to the resulting conic. Multiply the local Hilbert
symbols of its value against the corresponding entry of the second
triple, evaluating the tangents at the same local point. One may move
off zeros by local continuity when the required values are nonzero.
Changing rational scale has no effect by reciprocity.

For clarity, if the first triple is $(b_1,b_2,b_3)$, the cover
is the intersection specified by
\[
 b_2y^2-b_1x^2=2dP(t')^2,\qquad
 b_1x^2-b_3z^2=2dM(t')^2.
\]
Eliminating $x$ gives the conic paired against the first entry.
Omitting $y$ or $z$ gives those for the second or third entry.
For example, a target $W_q$ uses the first and third tangents.
At a place where a tangent vanishes at the chosen point one may
take a nearby point avoiding the finitely many zeros on the smooth
cover. Below we either evaluate at nonzeros or show that the symbol
is constant away from the zeros.

\subsection{The internal entries}
For a source $A>1$ fix a branch at every split finite prime of
$\Q(\sqrt A)$. For a rational norm $U$ fix $\beta_U$ of norm $U$ and put
\[
 T_A(U;b)=\prod_{l\ {\rm split}} ((\beta_U)_l,b)_l.
\]
The product includes the split prime two, whose factor is one
since the targets $b$ are squares in $\Q_2$.
The subscript $l$ on $\beta_U$ denotes the chosen embedding into
$\Q_l$. A rational prime ramifying in the quadratic field is excluded
from this product. Such places must still be checked in the pairing.
We fix the norm solution for each $(A,U)$ once and for all, also when
$b$ overlaps $A$. At almost every odd prime both entries are units,
so the product is finite after trivial factors are removed.
With these choices $T_A(U;b)$ is multiplicative in $b$. The factors supported
on $2,\B,\infty$ occurring as norm arguments below are norms by the
local criterion and Hasse--Minkowski. Indeed the old finite primes
split, the arguments are squares at primes dividing $A$, and elsewhere
they are units at unramified primes. The same criterion gives norms
$\pm2d$ since at $l\mid A$ the ratio $\pm2d/(-A)$ is a local square.
For $W_A$, $p$ is a norm by quadratic reciprocity and the conditions
at $A$. For $Y_A$, $N_p$ is a norm since every $s_i$ splits and $N_p$
is square at each prime dividing $A$.

\begin{lemma}\label{entries}
With the indicated choices one has for $q\in I$, $q\nmid A$,
\[
 \langle W_A,W_q\rangle=T_A(p;q)T_A(-\nu\ell;q)T_A(S;q).
\]
For any two allowed $Y$ classes with first index $A>1$,
\[
 \langle Y_A,Y_B\rangle=T_A(N_p;B)T_A(\nu;B)T_A(S;B).
\]
In particular entries whose indices omit a varying prime of $d$ are
independent of that prime when the indices remain admissible.
\end{lemma}
\begin{proof}
For $W_A$ the relevant conics, in coordinates $x,y,z,t'$ on the cover, are
\[
 y^2-Az^2=2dS(t')^2,\qquad y^2-Ax^2=2dP(t')^2.
\]
For $Y_A$ they are
\[
 z^2-Ay^2=-2dS(t')^2,\qquad z^2-Ax^2=-2dM(t')^2.
\]
Take norm points at $t'=1$ by multiplying a common element of norm
$2d$ or $-2d$ by the chosen norm solutions for the remaining factors.
For a conic $u^2-Av^2=U(t')^2$ and point $\alpha+\beta\sqrt A$ use
the tangent $\alpha u-A\beta v-Ut'$. At a split prime set $t'=0$,
the two subtracted variables equal to one and the common variable to
a square root of $A$. The two values multiply to the indicated branch
product up to a square, choosing the sign to select that branch.
Indeed if $r^2=A$, a tangent at the indicated point has value
$r(\alpha-r\beta)$. Take $-r$ to be the chosen square root for
evaluating $\alpha+\beta\sqrt A$. In the product both $r$ and the
common norm element occur twice. Since Hilbert symbols are bilinear,
only the factors in the statement remain.
At two and infinity the target is a square.

At inert odd primes the relevant conics are unimodular, since primes
of the norm arguments split or ramify. The norm points are integral
units in the unramified extension. A primitive local point projects
primitively to both conics by their equations. Otherwise the omitted
coordinate would also vanish modulo the prime by the other equation. In hyperbolic coordinates
$2uv+cw^2=0$ with $c$ a unit and the tangent point $(1,0,0)$, a
nonzero tangent value $v$ has even valuation. Indeed if $v$ is a
nonunit then $u$ is a unit. Such coordinates result from pairing the
primitive isotropic vector with a vector of unit pairing and subtracting
a multiple to make the latter isotropic. The target is a unit here.

At $l\mid A$ the $W$ target is square. For $Y$, write the norm
points as $\alpha_i+\beta_i\sqrt A$. Norm valuation one forces
$l\mid\alpha_i$ and $\beta_i$ a unit, by the opposite parities of
the two valuations. Set $t'=1,z=0$ and take the two remaining variables
$v_i$ with squares $2dS/A,2dM/A$, respectively. These are unit squares.
Choose $v_i\equiv-\beta_i\bmod l$. The tangent values
$A(v_i^2-\beta_i v_i)$ have class $2A$, so the product is square even
if $l\mid B$. This proves both formulas.
\end{proof}

\subsection{The mixed entries}
\begin{lemma}\label{cross}
For $a\in I$ prime,
$\langle W_a,Y_B\rangle$ is a sign multiplicative in $B$ depending
only on $a,d,S,B$ once the branches and a norm solution for
$(a,d,S)$ have been fixed, times a factor equal to one if $a\nmid B$ and
otherwise equal to
\[
 \left(\frac{x_0-z_0}{a}\right),\qquad
 x_0^2=-2dP/a,\qquad z_0^2=-2dS/a\pmod a .
\]
\end{lemma}
\begin{proof}
Take tangents $\alpha y-a\beta z-2dS t'$ and $x-z$ using
$N(\alpha+\beta\sqrt a)=2dS$ fixed independently of $p$ and
$x^2-z^2=(2dM/a)(t')^2$. At odd split places use
$(x,y,z,t')=(1,\sqrt a,-1,0)$. With these choices the constant factor is
\[
 c(a,B;d,S)=\prod_{l\ {\rm odd\ split}}
   \big(2\sqrt a(\alpha+\beta\sqrt a),B\big)_l .
\]
Only the second entry varies with $B$. In particular, the constant
can be evaluated as a character of the product $B$ using the chosen
branches without knowing the factorization of $N_p$. At inert odd primes dividing $M$ the
target is square. At the others both conics are unimodular as above
($p$ splits by reciprocity). Only $a\mid B$ needs further work.
At $a$ put $y=0,t'=1$, taking the displayed roots locally with
$z_0\equiv-\beta\bmod a$. Now $a\in I\cap J$, so $P,S,M$ are square units at $a$.
The norm equation gives $\beta^2\equiv z_0^2\bmod a$.
The first tangent value is $a(z_0^2-\beta z_0)$, of class $2a$.
It pairs trivially with $B$ because every other prime of $B$ is
a square at $a$ and $(2a,a)_a=(-2,a)_a=1$.
The second is a unit, since $z_0^2-x_0^2$ is a unit.
Its symbol against $B$ is the stated Legendre symbol as $v_a(B)=1$.
Changing the sign of $x_0$ leaves the symbol unchanged since
$z_0^2-x_0^2=-2dM/a$ is a square unit there. The same holds for
$z_0$ since $-1$ is square.
\end{proof}

\subsection{Prescribing a branch at each prime factor}
When $q\mid d$ and $q\nmid A$, $T_A(U;q)$ is unchanged if the
norm solution is changed with branches held fixed. By Hilbert 90 the
ratio is $\gamma/\bar\gamma$, of split squareclass $N\gamma$.
Indeed $\gamma/\bar\gamma=N\gamma/\bar\gamma^2$.
At inert primes $N\gamma$ has even valuation and $q$ is a unit.
At primes dividing $A$ the target $q$ is square by reciprocity and
the tuple conditions, and at two and infinity it is square as well. Apply
Hilbert reciprocity to $(N\gamma,q)$. We use this freedom only for the
moving prime, retaining the original factors at all other targets.
In contrast, exchanging the two branches at $l$ can change the
symbol by $(U,q)_l$, since the product of the two components of
$\beta_U$ is $U$. This is why we first fix branches and then vary
solutions. The following construction incorporates prescribed
quadratic characters in the varying symbol.

\begin{lemma}\label{short}
Let $U=p$ for a $W$ source and $U=N_p$ for a $Y$ source. Assign bits
$e_s$ for $s\mid U$. There exist primitive integers $x,y,z$ and
a positive $D_*<\sqrt{2A}$ dividing $U$, all fixed before $q$ varies,
such that
\[
 x^2-Ay^2=Uz^2,\quad |x|<\sqrt{2AU},\quad |y|<\sqrt{2U},
 \quad 0<z<\sqrt{2A}.
\]
For $q\nmid AUz$ in the twisting product,
\[
 T_A(U;q)\prod_{s\mid U}(s/q)^{e_s}
       =\chi_q\big(D_*(x+y\sqrt A)\big),
\]
where $\chi_q$ denotes the quadratic character on the chosen split branch.
For $U=p$ take $e_p=0$, so $D_*=1$.
\end{lemma}
\begin{proof}
At $s\mid U$ impose $x\equiv(-1)^{e_s}\sqrt A\,y\bmod s$ on the
chosen branch. At $l\mid A$ impose $x\equiv\sqrt U\,z\bmod l$, and
impose $x-y-z\equiv0\bmod2$. These conditions give a lattice of
determinant $2AU$ on which $2AU\mid x^2-Ay^2-Uz^2$.
Indeed $A,U$ are coprime odd squarefree integers. For each fixed
$y,z$ the congruences determine exactly one class of $x\bmod 2AU$.
At primes of $U$ and $A$ the equation holds by the chosen roots,
and at two we use that a square equals its argument modulo two.
The cylinder $|x|<\sqrt{2AU},\ Ay^2+Uz^2<2AU$ has volume
$4\sqrt2\pi AU>16AU$. Minkowski gives a nonzero point, hence equality
in the norm equation. Since $A$ is nonsquare, $z\ne0$.
Make $z$ positive and divide by the common divisor $g$.

At any $s\mid U$ at most one branch of the primitive numerator is
divisible by $s$, since otherwise $s\mid x,y$ and squarefreeness forces
$s\mid z$. Exactly one has odd valuation. If $s\nmid g$, the congruence survives division.
For $e_s=0$ it makes $x-y\sqrt A$ divisible by $s$, and for
$e_s=1$ it makes $x+y\sqrt A$ divisible. Thus the valuation parity
of $x+y\sqrt A$ on the chosen branch equals $e_s$ unless $s\mid g$.
When $s\mid g$ the lattice congruence gives no such guarantee. Let $D_*$ be the product of the primes
where it differs. Then $D_*\mid g<\sqrt{2A}$, and $p$ exceeds this bound.

Use $(x+y\sqrt A)/z$ as norm solution. At $q$ this gives the
character of the numerator times $(z/q)$. At odd split $l\ne q$ it
gives $(q/l)$ to the valuation of the numerator minus $v_l(z)$.
The denominator factors cancel by reciprocity since inert primes cannot
divide $z$ by primitivity, and two and primes of $A$ are squares at $q$.
Outside $U$ the split numerator valuations are even by the same
primitivity argument. To see the correction explicitly, let $e'_s$ denote the actual
valuation bit after division. We have proved
\[
 T_A(U;q)=\chi_q(x+y\sqrt A)\prod_{s\mid U}(s/q)^{e'_s}.
\]
Multiplication by the prescribed character leaves precisely the
primes dividing $D_*$.
\end{proof}

%% file: analytic.tex
\section{Counting points with prescribed residues}\label{count}
We will average products of characters over a box or over a quadric.
For the latter we need the same main term at every compatible residue.
An upper bound on each residue separately would lose the cancellation.
Write $e(z)=\exp(2\pi iz)$ and $e_l(z)=e(z/l)$.

\subsection{The complete sums used below}
Only odd moduli and a unit first argument are needed. With a star
restricting to units and a bar denoting inversion, we use
\begin{equation}\label{kloo}
 \left|\sum_{x\bmod l}^{*}e_l(ux+v\bar x)\right|
 \le \tau(l)\sqrt l\qquad ((u,l)=1).
\end{equation}
For primes this is Weil's bound \cite{Weil}, with a Ramanujan sum
when $v=0$ modulo the prime. Here is the reduction for the other moduli.
The Chinese remainder theorem (CRT) splits the sum, multiplying $u,v$
by units in each component. Write $l=s^a$ with $s$ an odd prime,
$a\ge2$, and $f(x)=ux+v/x$. If $a=2b$, write $x=y+s^b z$ with
$y$ a unit modulo $s^b$ and $z$ arbitrary modulo $s^b$.
Summing over $z$ forces $f'(y)=0\bmod s^b$. There are at most two
such $y$, since $uy^2=v$ has only simple unit roots modulo $s$.
Each contributes at most $s^b$.

If $a=2b+1$, $b\ge1$, use the same $y$ and take $z\bmod s^{b+1}$.
Then
\[
 f(x)\equiv f(y)+s^b z f'(y)+s^{2b}z^2 v/y^3\pmod{s^{2b+1}}.
\]
Summing first over the lifts of $z\bmod s$ again forces
$s^b\mid f'(y)$. For a surviving $y$, $v$ is a unit, so the remaining
sum modulo $s$ is a quadratic Gauss sum of modulus $\sqrt s$.
This gives $2s^{a/2}$ in both cases and proves \eqref{kloo}.

\subsection{A common term on a quadric}
\begin{lemma}\label{quad}
Let $P_0\ge2$ be an integer, $F=\sum_{i=1}^4 a_i x_i^2$,
$1\le|a_i|\le D\le P_0$, $0<|b|\le P_0^4$. Suppose $R$ is
positive, squarefree and prime to $2b\prod_i a_i$. All coefficients
and $b$ are integers. For a fixed smooth product
weight $w$ supported on $[-2,2]^4$ and any $\lambda\bmod R$ satisfying
$F(\lambda)\equiv b\bmod R$,
\[
 \sum_{\substack{F(x)=b\\x\equiv\lambda\bmod R}}w(x/P_0)
 =H_0+O_{w,\eps}(D^7 R P_0^{3/2+\eps}),
 \qquad |H_0|\ll_w D^2P_0^2 R^{-3}\tau(R)\log(2P_0).
\]
Here $H_0$ is independent of $\lambda$ and $\tau$ counts divisors.
\end{lemma}
\begin{proof}
\emph{Arc decomposition.}
Insert the identity
\[
 \ind_{F(x)=b}\ind_{x\equiv\lambda\bmod R}
 =R^{-4}\sum_{v\bmod R} e_R(v\cdot(x-\lambda))
 \int_{\mathbb R/\mathbb Z}e(\alpha(F(x)-b))\,d\alpha .
\]
Here and below vector residues have four components.
Dissect the circle at mediants of neighboring Farey fractions of order
$P_0$. Write $\alpha=a/l+\beta$, $l\le P_0$, $|\beta|\le1/(lP_0)$.
For fixed $l,\beta$, the allowed inverses $\bar a\bmod l$ form a cyclic
interval. Indeed the neighboring denominators are the representatives of
$\pm\bar a$ in $(P_0-l,P_0]$, and the distances to the mediants are
$1/(l(l+l'))$ for these neighbors $l'$. Treat the arc at zero modulo one
as a single arc. In particular, for positive $\beta$ the right
neighbor has to satisfy $l'\le (l\beta)^{-1}-l$, a single cutoff
on the indicated representatives. Negative $\beta$ uses the other
neighbor. The cutoff is imposed on inverses among units.

For $x=x_0+lz$ apply Poisson summation in $z$ to the smooth factor
$w(x/P_0)e(\beta F(x)+v\cdot x/R)$. The frequency $c$ contributes
$e_l(c\cdot x_0)$ and a shift by $-v/R$ in its Fourier transform.
Summing over $x_0$ gives the integrand
\[
 \frac{P_0^4 e(-\beta b)}{R^4 l^4}
 \sum_{v\bmod R}e_R(-v\cdot\lambda)\sum_{c\in\Z^4}
 e_l(-ab)S_l(a,c) I(\beta P_0^2,P_0(c/l-v/R)),
\]
where $v$ has four coordinates,
\[
 S_l(a,c)=\sum_{x\bmod l}e_l(aF(x)+c\cdot x),\qquad
 I(t,\xi)=\int w(y)e(tF(y)-\xi\cdot y)\,dy.
\]
For $T=1+|t|$ one has
\[
 |I(t,\xi)|\ll_w T^{-2}(1+|\xi|_\infty/(DT))^{-8}.
\]
The product weight separates the four integrals. For $|t|\ge1$,
the second derivative estimate saves $O(|t|^{-1/2})$ in each
coordinate since $|a_i|\ge1$. For smaller $t$ use the trivial bound.
If $M=|\xi|_\infty$ exceeds a sufficiently large multiple of $DT$,
integrate by parts ten times in a coordinate attaining $M$. There
the phase derivative has magnitude at least $M/2$ and the second
derivative is $O(DT)$. This gives $O_w(M^{-10})$ in that coordinate
alone. The other three contribute $O_w(T^{-3/2})$ together, so the
claim follows from $M\ge DT\ge T$.

\emph{The terms with zero real frequency.}
First combine the terms $c/l=v/R$ before taking absolute values.
Putting $g=(R,l)$, $v$ runs over the multiples of $R/g$, and for each such $v$
there is exactly one $c$. Orthogonality modulo $g$ applies to the
phase $e_R(v\cdot(x-\lambda))$. The normalized
finite sum, before multiplication by $e_l(-ab)$, is
\[
 (g/R)^4\sum_{x\bmod l,\ x\equiv\lambda\bmod g} e_l(aF(x)).
\]
If a prime $s\mid g$ satisfies $s^2\mid l$, translation in the last base-$s$
digit of a coordinate with unit derivative gives zero in the prime power
component. Indeed for $s^j\Vert l$, $j\ge2$, replacing $x_i$ by
$x_i+z s^{j-1}$ preserves the prescribed class modulo $s$ and
changes $F$ by $2a_i x_i z s^{j-1}$ modulo $s^j$. Some $2a_i x_i$
is a unit by compatibility and $s\nmid 2b$. Summing over $z\bmod s$
therefore gives zero. This uses squarefreeness of $R$.
Otherwise $(g,l/g)=1$, and on the $g$ component the phase of $F(x)-b$
is trivial. This proves independence of $\lambda$. The remaining
Gauss sums have product bounded by $4D^2(l/g)^2$, using the elementary
one-dimensional bound $\sqrt{l'(2a_i,l')}$ at modulus $l'$ by differencing.
Integrating the zero frequency costs $O(P_0^{-2})$, so these terms total
\[
 \ll D^2P_0^2R^{-4}\sum_{l\le P_0}(l,R)^2/l
 \ll D^2P_0^2R^{-3}\tau(R)\log(2P_0).
\]

In the first bound we used at most $l$ numerators and
$l^{-4}g^4(l/g)^2 l=g^2/l$. For the second bound, sum
$\sum_{s\mid R}s^2\sum_{l\le P_0,\,s\mid l}1/l$.
Explicitly, let $\mathcal I_{a,l}$ be the interval of $\beta$ on
the original arc. Write $g=(l,R)$ and $m=l/g$. Then
\[
 H_0=\frac{P_0^4}{R^4}
 \sum_{\substack{l\le P_0\\(g,m)=1}}\frac{g^4}{l^4}
 \sum_{a\bmod l}^{*}
 \left(\sum_{x\bmod m}e_m(a\bar g(F(x)-b))\right)
 \int_{\mathcal I_{a,l}}e(-\beta b)I(\beta P_0^2,0)\,d\beta ,
\]
where $\bar g$ is taken modulo $m$ and the inner finite sum is one
for $m=1$. No term depends on $\lambda$.

\emph{Completion on the remaining frequencies.}
Fix $l,\beta,c,v$ with $c/l\ne v/R$. The integral is independent
of the numerator. Expand the indicator of the inverse interval
on $\Z/l\Z$ with normalization $1/l$. Its coefficient at
$0<|u|\le l/2$ is $O(1/|u|)$ by the geometric sum formula, so completion
costs $O(\log(2l))$ in absolute sum. Switching between the right and
left neighbors replaces $-\bar a$ by $\bar a$, changing only the sign
of the completion index $u$. Let $l_b$ be the part of $l$ supported on primes dividing
$B=|2b\prod a_i|$, and $l_g=l/l_b$. For every integer $u$,
\[
 \left|\sum_{a\bmod l}^{*}e_l(-ab+u\bar a)S_l(a,c)\right|
 \ll_\eps D^2 l^{5/2}l_b^{1/2}P_0^\eps .
\]
The bad component costs $O(D^2l_b^3)$ by the preceding Gauss bound.
All CRT multipliers are units. More explicitly, set $m=l_g>1$,
$\gamma=l_b^{-1}\bmod m$. Completing the square in coordinate $i$
on this component gives
\[
 e_m(-\gamma\bar a\,\overline{4a_i} c_i^2)
 \left(\frac{\gamma a a_i}{m}\right)G_m,\qquad
 G_m=\sum_{x\bmod m}e_m(x^2),\quad |G_m|=\sqrt m .
\]
The four Jacobi symbols have product independent of $a$. After
multiplication by the original and completion phases the good sum
is a constant of modulus $m^2$ times the sum in \eqref{kloo} with
arguments $-\gamma b$ and $\gamma(u-\sum_i\overline{4a_i}c_i^2)$.
Thus the bound before interval completion is
$O(D^2 l_b^3 l_g^{5/2}\tau(l_g))$, also valid for $l_g=1$.
The factors $\tau(l_g)$ and $\log(2l)$ together are $O_\eps(P_0^\eps)$.

\emph{Summing the nonzero frequencies.}
Put $\eta=DTl/P_0\le2D$ on the arc. For each $v$ the nonzero distances
$|c-lv/R|_\infty$ are at least $1/R$. Extract one power of decay and sum
the remaining seven over the lattice to bound the sum of absolute integrals
at fixed $t$ by $O(T^{-2}(1+\eta)^4\min(1,R\eta))$.
This lattice estimate follows by enclosing translates in shells
of width $\max(1,\eta)$, using $O((1+\eta)^4(j+1)^4)$ points up
to the $(j+1)$st shell. For each $v$ the integral of the bound is
\begin{align*}
 &\ll P_0^{-2}\int_{|t|\le P_0/l}T^{-2}(1+\eta)^4 R\eta\,dt\\
 &\ll P_0^{-2}D^5R(l/P_0)\log(2P_0).
\end{align*}
There are $R^4$ choices of $v$, canceling $R^{-4}$. For any
$\delta>0$ the total error is therefore at most a constant times
\begin{align*}
 &\sum_{l\le P_0}\frac{P_0^4}{l^4}
    \big(D^2 l^{5/2}l_b^{1/2}P_0^\delta\big)
    \big(P_0^{-2}D^5R(l/P_0)\log(2P_0)\big)\\
 &=D^7R P_0^{1+\delta}\log(2P_0)
    \sum_{l\le P_0} l^{-1/2}l_b^{1/2}.
\end{align*}
For fixed $l_b$ the inner sum over $l_g$ is
$O((P_0/l_b)^{1/2})$. Thus
\[
 \sum_{l\le P_0} l^{-1/2}l_b^{1/2}
 \ll P_0^{1/2}\prod_{s\mid B,\ s\ {\rm prime}}(1-s^{-1/2})^{-1}
 \ll_\eps P_0^{1/2+\delta},
\]
since $B\le2P_0^8$. Indeed for all large primes $s$,
$(1-s^{-1/2})^{-1}\le s^{\delta/8}$, and the smaller primes
cost a constant depending on $\delta$. Use $\delta=\eps/3$ both
in the completion and in this product estimate and absorb the logarithm
in $P_0^\delta$. The result is $O_{w,\eps}(D^7R P_0^{3/2+\eps})$.
\end{proof}

\subsection{A congruence in a rectangle}
\begin{lemma}\label{box}
Let $A\mid d$, $f=x^2-Ay^2$, and let $U_0\ll\sqrt X$ be odd squarefree
with at most $\sqrt h$ prime factors, coprime to $2A$. In a box with sides
$H_1\asymp\sqrt{AX},H_2\asymp\sqrt X$ impose $f\equiv b\bmod U_0$
for a unit $b$. Let $R\le X^{.0016}$ be coprime to $U_0$.
For any function of $(x,y)\bmod R$ of modulus at most one and mean zero,
where the mean is over all $R^2$ pairs, its sum over this set is
$\ll (H_1H_2/U_0)X^{-.20}$. For the constant one it is
$\ll (H_1H_2/U_0)\exp(O(\sqrt h))$.
\end{lemma}
\begin{proof}
Write $M_0=U_0$ for this proof, and let $\Psi$ be the indicator
of the conic modulo $M_0$. Its unnormalized Fourier transform is
\[
 \widehat\Psi(a,c)=\sum_{x,y\bmod M_0}\Psi(x,y)e_{M_0}(ax+cy).
\]
At a prime $l\mid M_0$, the zero frequency costs at most $2l$ by
fixing $y$. For $(a,c)\ne(0,0)\bmod l$, additive orthogonality gives
\[
 l^{-1}\sum_{v\bmod l}e_l(-vb)
 \sum_{x\bmod l}e_l(vx^2+ax)
 \sum_{y\bmod l}e_l(-vAy^2+cy).
\]
The term $v=0$ vanishes. Completing both squares leaves a factor
of modulus one independent of $v$, times a Kloosterman sum with
arguments $-b$ and $(c^2/A-a^2)/4$ modulo $l$. The two factors of
the quadratic character of $v$ have canceled. By \eqref{kloo}
and CRT, with $s=(a,c,M_0)$,
\[
 |\widehat\Psi(a,c)|\le 2^{\omega(M_0)}\sqrt{M_0s}.
\]

Fix a residue $\lambda\bmod R$ of the pair. Write its two coordinates
as $\lambda_i+Rz_i$, where $z_i$ belongs to an interval of
$N_i=H_i/R+O(1)$ consecutive integers. Denote the corresponding
exponential sums by $D_i(u)=\sum_{z_i} e_{M_0}(-u z_i)$.
The count in this class is
\[
 M_0^{-2}\sum_{a,c\bmod M_0}\widehat\Psi(a,c)
 e_{M_0}(-a\lambda_1-c\lambda_2)D_1(Ra)D_2(Rc).
\]
The zero term with $N_i$ replaced by $H_i/R$ is independent of
$\lambda$. It cancels for a mean-zero test. For the constant test
its total is $O(2^{\omega(M_0)}H_1H_2/M_0)$. Over all classes
the rounding error is at most a constant times
\[
 2^{\omega(M_0)}\big(R(H_1+H_2)+R^2\big)/M_0 .
\]

For the other terms fix the exact gcd $s$. To bound their absolute
sum we enlarge to all frequencies divisible by $s$, keeping track of
which coordinates vanish. As $R$ is a unit modulo $M_0$, the geometric
sum estimate gives
\[
 \sum_{\substack{u\bmod M_0,\ s\mid u\\u\ne0}}|D_i(Ru)|
 \ll \sum_{1\le j\le M_0/(2s)} M_0/(sj)\ll (M_0/s)L .
\]
The zero coordinate has size $N_i$. After summing over $\lambda$
the two nonzero coordinates and the single nonzero coordinate
therefore contribute at most
\[
 \frac{R^2\,2^{\omega(M_0)}}{M_0^2}
 \sum_{s\mid M_0}\sqrt{M_0s}
 \left\{\left(\frac{M_0L}s\right)^2+
  \frac{M_0L}s\left(\frac{H_1+H_2}R+O(1)\right)\right\}
\]
up to a constant. The Fourier bound contributes $2^{\omega(M_0)}$,
and the divisor sum costs at most $\sum_{s\mid M_0}s^{-1/2}$.
Each is at most $\tau(M_0)\le2^{\sqrt h}$. Thus division by
$H_1H_2/M_0$ bounds this relative error by
\[
 \ll \exp(O(\sqrt h))L^2
 \left(\frac{R^2 M_0^{3/2}}{H_1H_2}
    +R\sqrt{M_0}\left(\frac1{H_1}+\frac1{H_2}\right)\right).
\]
The two exponents of $X$ are at most $-.2468+o(1)$ and
$-.2484+o(1)$, respectively. Rounding costs $X^{-.4984+o(1)}$
or less. This proves both assertions, including $M_0=1$ where
there are no nonzero frequencies.
\end{proof}

%% file: replacement.tex
\section{Averaging over the twisting primes}
Let $N=|\mathcal Q|\asymp Z/\log Z$ by the prime number theorem in
fixed progressions. We use the quadratic large sieve
\cite[Theorem 1, p.~237]{HB} in the form
\[
 \sum_{m\le U}^{*}\left|\sum_{l\le V}^{*}a_l(l/m)\right|^2
 \ll_\eps (UV)^\eps(U+V)\sum_l|a_l|^2 ,
\]
where stars restrict to positive odd squarefree integers.

Two uses of this inequality are needed. We first count tuples
with all prescribed mutual symbols positive. Then we show that
for most $p$ the local constraints at the individual factors of $N_p$
have the expected rank in such a tuple.

\begin{lemma}\label{clique}
Let $K_i(T)$ count ordered admissible $i$-tuples from $T\subset\mathcal Q$.
For $i\le n$, $|T|\ge4^i\lceil Z^{.85}\rceil$,
\[
 K_i(T)=2^{-\binom i2}|T|^i\exp(O(i^2e^{-10h})).
\]
The proportion of pairs failing coprimality or \eqref{span}, or having
$t>\sqrt h$, is negligible.
\end{lemma}
\begin{proof}
\emph{Counting tuples.}
Write $s=|T|,\delta=e^{-10h}$. Let $T_q$ consist of the
$q'\in T$ with $(q'/q)=1$. Reciprocity gives a symmetric relation,
and $q$ itself is never in $T_q$. With $\eps=.05$ in the sieve,
\[
 \sum_{q\in T}\big(2|T_q|-(s-1)\big)^2
 =\sum_{q\in T}\left|\sum_{q'\in T}(q'/q)\right|^2
 \ll Z^{1.1}s.
\]
Since $s\delta\to\infty$, the proportion for which
$\big|2|T_q|-s\big|>\delta s$ is
$O(Z^{1.1}/(s\delta)^2)=O(e^{-28h})$, using $s\ge e^{68h}$.
Write $M_i(s)=2^{-\binom i2}s^i$. The recurrence is
\[
 K_i(T)=\sum_{q\in T}K_{i-1}(T_q),\qquad
 M_i(s)=sM_{i-1}(s/2).
\]
For good $q$, $|T_q|\ge s/4$ and the size threshold holds at
$i-1$. The ratio $M_{i-1}(|T_q|)/M_{i-1}(s/2)$ is
$\exp(O(i\delta))$. For bad $q$ use $K_{i-1}(T)$, at relative
cost $O(2^{i-1}e^{-28h})$ times the previous upper error factor.
For a lower bound simply omit these vertices. Thus at step $i$ the
logarithmic error increases by $O(i\delta+2^i e^{-28h})$.
Summing from the identity $K_1(T)=s$ proves the claim.
The full pool qualifies since $68+2\log 4<80$.

\emph{The exceptional divisors.}
For fixed $d$, noncoprime rows number $O(h(X/Z+1))$ by congruences.
Also $\sum_{m\ll X}2^{\omega(m)}\ll XL$ by the divisor bound on average,
and $p\mapsto N_p$ is injective. This handles large $t$.

Every $f_q$ with $q\in J$ has zero coordinate sum. Failure of
\eqref{span} therefore gives a vector orthogonal to these columns
outside the line of constant vectors. Taking its support or complement yields
$N_p=gu$, $1<g\le\sqrt{N_p}$, with no $q\mid d$ at which both $g,u$
are nonsquares. Indeed such a prime would be in $J$ with dot
product one against the vector. For $t=1$ this failure is impossible.
We now bound the loss from the possible $g$ without conditioning the
prime count on the factorization of $N_p$.

Call an odd squarefree $g$ coprime to $\prod_{b\in\B}b$
exceptional if fewer than $N/4$ pool primes give $(g/q)=-1$.
For $1<g\ll\sqrt X$ the reciprocal sum of exceptional $g$ is negligible.
Indeed their character sums have modulus at least $N/3$ since at most
$O(L)$ pool primes divide $g$.
For $g\le Z^{.1}$ use reciprocity and the Bombieri--Vinogradov theorem
in prime-counting form \cite[Chapter 17]{IK}. The main term cancels
on each allowed fixed class modulo $8\prod_{b\in\B} b$ by the
nonprincipal character modulo $g$. The factor $O_\B(g)$ multiplying
the maximum progression error at modulus $8g\prod b$ cancels the
reciprocal weight. More explicitly, if $M=8\prod_{b\in\B}b$
and $\Delta(Z;m)$ is the maximum over reduced classes of the
absolute discrepancy on $(Z/2,Z]$ from the logarithmic integral
divided by $\varphi(m)$, the contribution to the reciprocal sum is
\[
 \ll_{\B} N^{-1}\sum_{g\le Z^{.1}}\Delta(Z;Mg)
 \ll_{A,\B}(\log Z)^{-A}
\]
for each $A>0$. Here $M$ is fixed, so both endpoints are within
the range of Bombieri--Vinogradov and the loss from $Z/N$ can
be absorbed by increasing the logarithmic exponent.
Since $\log Z\asymp\sqrt L$, this saving is negligible. For $Z^{.1}<g\le Z^3$, a dyadic interval
of size $T$ contributes
$O((ZT)^{.01}(Z+T)/(TN))$ by the quadratic large sieve applied to the
pool indicator. In fact the reciprocal sum in $T<g\le2T$ costs
at most
\[
 \frac{9}{TN^2}\sum_{T<g\le 2T}^*
       \left|\sum_{q\in\mathcal Q}(g/q)\right|^2
\]
and we use $(g/q)=(q/g)$. The bound is
$O(Z^{.04}(1+Z^{.9})/N)$ in this range.
For $T\ge Z^3$ return to $(g/q)$, enlarge the nonnegative
second moment to all integers $g$, and expand the square
in the interval. Distinct primes have zero mean over their joint period,
so the contribution is $O(1/N+Z^2/T)$. These bounds survive $O(L)$ intervals.

For exceptional $g$ we may count all $u\ll X/g$ and then divide
by $|\cP|$, losing only $O(L)$ against the reciprocal sum.

\emph{Counting the remaining failures.}
For other $g$ retain each negative pool prime independently with
probability $1/2$ and every other prime surely. The random subset $T$
exceeds $.9N$ in size with probability $O(1/N)$ by variance.
Writing $k_d(g)$ for the number of negatives in $d$, we obtain
\[
 \E_d 2^{-k_d(g)}=\E K_n(T)/K_n(\mathcal Q)
 \ll .91^n+1/N
\]
by enlarging small subsets to size $\lceil .9N\rceil$. For fixed $g,d$
each prime with $(g/q)=-1$ requires $(u/q)=1$, since we have
already excluded noncoprime rows. Thus a complete period modulo $d$
contains at most $d2^{-k_d(g)}$ possible residues for $u$. Counting
$u\ll X/g$ in full periods and one final partial period costs
$O((X/g+d)2^{-k_d(g)})$. We have $d\le C\ll X/g$, and each
$gu$ determines at most one $p$. Consequently the remaining
proportion is
\[
 \ll \frac X{|\cP|}\sum_{1<g\ll\sqrt X}g^{-1}
           (.91^n+1/N)\ll L^2(.91^n+1/N).
\]
In this last upper bound the sum has been enlarged after using the
estimate for nonexceptional $g$.
\end{proof}

\section{Simultaneous replacement of the alternating blocks}\label{replace}
Order the twisting primes uniformly. On the rows retained by
Lemma~\ref{clique}, take the first $t-1$ independent columns from
$J$ greedily, with index set $H$. For $i\in J\setminus H$ let
$H_i\subset H$ be the unique subset whose columns sum to $f_{q_i}$.
A basis of $Y$ consists of the indices $q_i\prod_{a\in H_i}q_a$.
Use the prime basis of $W$. Retain the data
\[
 \mathcal A=(t,p\bmod d,(f_{q_i})_{1\le i\le n}).
\]
They determine the bases and, by Lemma~\ref{cross}, the mixed block.

For an ordered tuple $\mathbf q$ write $G_{\mathbf q}$ for the
retained set of primes $p$ (coprime, satisfying \eqref{span}, and
$t\le\sqrt h$). Denote the internal alternating matrices by
$U_p,V_p$ in the bases just specified, suppressing the tuple.
Write $\widetilde U_p,\widetilde V_p$ for independent uniform
alternating matrices with the same respective sizes.

\begin{prop}\label{replaceprop}
For each tuple let $\Phi_{\mathbf q}$ be any function of the displayed
data and the two internal matrices, of modulus at most one.
Uniformly for $|a(p)|\le1$ we have, for each $D>0$,
\begin{align*}
 &\E_{\mathbf q}\left|\frac1{|\cP|}\sum_{p\in G_{\mathbf q}}
 a(p)\left\{\Phi_{\mathbf q}(\mathcal A,U_p,V_p)
   -\E^*\Phi_{\mathbf q}(\mathcal A,\widetilde U_p,\widetilde V_p)
 \right\}\right| \ll_D L^{-D}.
\end{align*}
The outer average is uniform over ordered admissible tuples and
the inner expectation is only over the two new matrices.
\end{prop}

The test can vary with the tuple. In particular it can compute the
nullity after reinserting the original mixed block. The same weight
$a$ must work throughout the tuple average. The absolute value allows
an additional weight of modulus at most one on the tuple, but does
not allow a joint weight depending arbitrarily on both $p$ and $d$.
The proposition estimates a difference of averages. It does not assert
a uniform law after fixing any particular value of $\mathcal A$.

\begin{proof}
We first separate the current prime from the remaining entries. We then extend the resulting character sums to integral points and bound their moments.

\subsection{Ordering the replacements}
Partition the sum according to the value of $t$ and the index set $H$. The number of parts is at most
$\sum_{t\le\sqrt h}\binom n{t-1}=\exp(O(\sqrt h\log h))$.
Order the indices outside $H$ first, then those in $H$, in increasing
index order within each part. Each upper triangular entry in either
matrix is assigned to the earlier of its two indices. Replace all
entries assigned to an index together by independent fair bits.
If $F_i$ is the expectation of the test after the first $i$ groups
have been replaced, the difference is
$\sum_{i=1}^n(F_{i-1}-F_i)$. Only unreplaced entries occur as
arguments in this difference. In particular when the current index
belongs to $H$, no actual internal $Y$ entry still occurs.

Fix a step and denote its current prime by $q$, fixing all other
positions. The set of allowed extensions to an admissible tuple
now depends only on those positions. Set the test to zero at each pool prime that fails to
complete the fixed positions to an admissible tuple. At this step the test already averaged over
earlier bits is a function $\phi$ of a vector $v$ of current bits,
with the remaining entries and the data as parameters. Pad to a
fixed length $l\le2n$ by ignoring absent bits. Then the step costs
the sum of the nonconstant terms
\[
 \phi(v)-\E_{v'}\phi(v')
 =\sum_{0\ne\omega\in\F^l}\widehat\phi(\omega)(-1)^{\omega^tv},
 \qquad
 \widehat\phi(\omega)=2^{-l}\sum_{v'}\phi(v')(-1)^{\omega^tv'} .
\]
In particular $|\widehat\phi|\le1$, and a selected absent bit gives
coefficient zero. Each direction selects subsets of later endpoints
in the two blocks. By bilinearity and symmetry, the product of
their signs is one pairing for each nonempty subset, with the product
of the later classes as source. Write $A$ for the $W$ source index
and $B$ for the $Y$ source index. An empty subset contributes one.
A nonempty subset always gives a nontrivial source.

\subsection{Information available at a single step}
The following choices concern one Fourier direction. If a source
is absent, omit all associated choices and factors.
For a $Y$ source, partition by the symmetric difference of the borrowed
subsets $H_j$ of the selected later endpoints. This is determined
without $q$ once the candidate $H$ is fixed, since $i\notin H$.
It fixes $B$ and can go into the row coefficient. Separately prescribe
$H_i$ for the target. Its indicator must stay in the test of $f_q$.
To spell this out, let $S_Y$ be the selected later $Y$ indices,
$K$ the symmetric difference of the $H_j$ for $j\in S_Y$ and $D_0=H_i$, where $i$ denotes the
current index. Put $Q_D=\prod_{a\in D}q_a$. The source and target
indices are respectively
\[
 B=Q_{S_Y}Q_K,\qquad q Q_{D_0}.
\]
Every $j\in S_Y$ occurs once in $B$ outside $H$, so $B>1$ and
$q\nmid B$. The rule selecting $K$ can be used in the coefficient of
the row indexed by $p$. In contrast the condition
$f_q=\sum_{a\in D_0}f_{q_a}$ cannot be used there.
These choices cost at most $2^{2t}$. For a proposed $H$ enforce the
greedy choice by the data $\mathcal A$, setting the test to zero on
inconsistent inputs. All source conditions involving only the other
primes can be imposed in advance. If $i\in H$ one needs only the
remaining $W$ entries and the data for deciding the partition.

By Lemma~\ref{entries}, remaining internal entries, with no current
endpoint, can be fixed independently of $q$. Even when $i\in H$, no
remaining $Y$ entry can involve this prime. A label $\theta$ may record
$p\bmod(d/q)$, all other prime columns $f_{q_j}$, masks and remaining
internal entries. There are at most
\[
 C\,2^{2\binom n2+O(nt+n)}\le \exp(170h^2)
\]
labels, since $\log C=160h^2$, $2\binom n2\le4h^2$
and $nt=O(h^{3/2})$. The mixed block is evaluated inside the test from the full
tuple and $\mathcal A$, never inserted into a fixed coefficient.

For a fixed tuple of other primes and fixed choices of $K,D_0$ (when present),
we thus have a coefficient depending on the row $p$ alone, and a
bounded function of $(q,\theta,p\bmod q,f_q)$ multiplying the actual
pairing signs. We use no list of the integers $s_i$ in $\theta$.
Expand the latter function's dependence on
$f_q$ into at most $2^t$ characters $\prod_{s\mid N_p}(s/q)^{e_s}$,
again with coefficients bounded by one. Keep the tests of $p\bmod q$
(including coprimality and the required square conditions) outside this
expansion. For a $Y$ sign, first split the target into $q$ and the
prescribed borrowed product using the fixed branches of
Lemma~\ref{entries}. Put the borrowed factors in the row coefficient.
This gives an extension of the moving factor to all inputs before
Fourier expansion. Values at inadmissible $f_q$ are immaterial because
the coefficient being expanded vanishes there. This avoids requiring the prime alone to be a Selmer
class. The fixed norm arguments $-\nu\ell,\nu,S$ at $q$ contribute
only functions of $q$ for fixed sources.

Concretely put $T_B^Y(b)=T_B(N_p;b)T_B(\nu;b)T_B(S;b)$.
The extension just used is $T_B^Y(Q_{D_0})T_B^Y(q)$.
Even when $D_0$ meets $K$, the first factor is fixed as $q$ varies.
Use the freedom to change norm solution only in the second factor.
This also explains why the coefficient selecting $D_0$ must be
expanded along with the rest of the test.

For example, in Section~\ref{sharedexample} with the primes ordered
as displayed, the first column at $17$ is the only one selected for
$H$. At the step $q=89$ the later $Y$ source is $B=17\cdot257$.
For the target $17q$ we leave $T_B^Y(17)$ in the row coefficient
even though $17\mid B$. When varying $q$ we must still require
$f_q=f_{17}$ for this target. If instead $f_q=0$, the target
would be $q$ alone and the factor $T_B^Y(17)$ would be absent.

If $B$ occurs, absorb the character by Lemma~\ref{short} for $N_p$.
Record $D_*$ in $\theta$, increasing the label count to at most
$\exp(260h^2)$. For $A$ use the same lemma for $p$ with bit zero.
If only $A$ occurs the extra character is $(g_0/q)$ with $g_0\mid N_p$.
Replace $g_0$ by $U=\min(g_0,N_p/g_0)$, recording a swap bit and using
$(N_p/q)$ in the test if swapped. This leaves $(U/q)$, to be handled
below. In all cases the solutions and denominators are fixed before
varying $q$. Omit primes dividing a denominator, at mean unnormalized
cost $O(hX/N)$ since the product of denominators is $O(C)$ and
$q>Z/2$. Throughout this step divide by the full pool size $N$.

\subsection{The moment argument}
Write $f=x^2-Ay^2$, $g=u^2-Bv^2$ for the norms that occur, with
denominators $z,z'$ respectively. After these choices each row has
one point $\xi_p$ and one group label $\gamma_p$. The label contains
$\theta$, the denominators in use and, for $W$ alone, $U$. It is
fixed before $q$ varies. The selected points satisfy the applicable
identities $f=pz^2$, $g=N_p z'^2$. A single coordinate pair with
its denominator recovers $p$, since $\ell\ne0$.

In each group let $\psi_q$ denote the function modulo $q$ obtained
above. When both sources occur it has the form
\[
 C_q(\gamma,p_q)\,
 \chi_q(x+y\sqrt A)\chi_q(u+v\sqrt B),\qquad
 p_q=f/z^2\bmod q,\qquad |C_q|\le1.
\]
All fixed factors, including $\chi_q(D_*)$, are in $C_q$.
For $W$ alone omit the second character and include $(U/q)$ in
$C_q$. For $Y$ alone omit the first and take
$p_q=(g/z'^2-k)/\ell\bmod q$.
The omitted denominator primes, forbidden extensions of the tuple,
and zero residues of $p_q$ or $\ell p_q+k$ are assigned value zero.
Thus the extension does not test primality or factorization of a
new integer. For each permitted prime $q$ all source factors are
squares modulo $q$ by the tuple conditions.

Thus for each direction and each term of the character expansion
the summand factors as $c_p\,\psi_q(\gamma_p,\xi_p)$.
The row coefficient $c_p$, label $\gamma_p$ and point $\xi_p$
are fixed before summing over $q$. The condition on $D_0$ enters through the function expanded in
$f_q$, even when $D_0$ intersects $K$.
We need an upper bound for
\[
 \frac1N\sum_{q\in\mathcal Q}
 \left|\sum_p c_p\,\psi_q(\gamma_p,\xi_p)\right|,\qquad |c_p|\le1 .
\]
Choose $|\alpha_q|=1$ to realize each absolute value and set
$V=N^{-1}\sum_q\alpha_q\psi_q$. The $c_p$ do not depend on $q$.
Let $\mathcal X_\gamma$ be the larger integer set specified below
and let $w_\gamma$ be one on the box or a nonnegative majorant on
the quadric. For an even moment $b$ put
\[
 M_b=\sum_\gamma\sum_{\xi\in\mathcal X_\gamma}
        w_\gamma(\xi)|V(\gamma,\xi)|^b .
\]
The disjoint union contains the selected points with no multiplicity,
and their number is $O(X)$. H\"older therefore gives
\begin{equation}\label{hold}
 \left|\sum_p c_p V(\gamma_p,\xi_p)\right|
 \le |\cP|^{1-1/b}M_b^{1/b}\ll X(M_b/X)^{1/b}.
\end{equation}
It is only the nonnegative moment that is enlarged. In particular
we do not need a prime number theorem on these integer sets.

Expand $V^{b/2}\overline V^{b/2}$. For a tuple of $b$ pool primes
let $R$ be the product of the distinct primes. There are two cases.
\begin{enumerate}
\item A prime $q$ occurs exactly once. At that prime fix the nonzero
norm residues. The linear change
$(x,y)\mapsto(x+y\sqrt A,x-y\sqrt A)$ is invertible and the product
of its coordinates is fixed. The first coordinate runs through all
units with the other uniquely determined. The sum of its character
is zero, also after complex conjugation. The same holds for $B$.
The coefficient depends on the norm residues only. With two sources
the two changes of variables are independent, including when $A=B$.
The equation imposed below relates only the products of the coordinates.
CRT thus gives zero complete sum modulo $R$ over the compatible
residues. We shall pay the counting error, averaged with $N^{-b}$ over
at most $N^b$ tuples.
\item Every prime occurs at least twice. At most $b/2$ different primes
occur. Assign each position to one of $b/2$ slots and fill the slots
with primes. There are at most $b^b N^{b/2}$ choices. We may discard
all characters and pay the mass of the integer set times $b^bN^{-b/2}$.
\end{enumerate}

\subsection{One source}
Take $b=20h$, $R\le X^{.0016}$. For $W$ write $f=x^2-Ay^2=pz^2$,
using Lemma~\ref{short}. Group by $\theta,z,U$ and impose in the box
of Lemma~\ref{box}
\[
 f\equiv -k z^2/\ell\pmod {U_0},\qquad U_0=U/(U,z).
\]
The right side is a unit, since $U\mid N_p$ is squarefree and prime
to $2\ell k$. Also $(U_0,A)=1$. For the trivial extra character take $U=U_0=1$.
For $q\mid U$ set $\psi_q=0$ on this group as required
by coprimality. Thus $(R,U_0)=1$ for every nonzero term.
The test reads $f/z^2\bmod q$ as $p\bmod q$.
The bound $\sum_{U\ll\sqrt X}1/U_0\ll zL$ gives total box scale
$O(X A^{3/2}L)$ per $\theta$, since for fixed $z$ the loss from
$(U,z)$ is bounded by $z$ and
\[
 \sum_{z<\sqrt{2A}}\sum_{U\ll\sqrt X}
       \frac{\sqrt{AX}\sqrt X}{U/(U,z)}
 \ll X\sqrt A L\sum_{z<\sqrt{2A}}z\ll X A^{3/2}L.
\]
Only admissible squarefree $U$ with at most $\sqrt h$ prime factors
are used in Lemma~\ref{box}. We enlarged the sum only to estimate
its size.
For $Y$ alone use $g=u^2-Bv^2=N_p z'^2$, with $U_0=1$ and
$p=(g/z'^2-k)/\ell\bmod q$. The sides now have sizes $\asymp\sqrt{BX}$ and $\asymp\sqrt X$.
Summing the area over $z'<\sqrt{2B}$ gives $O(XB)$ per $\theta$.
All box side constants can be fixed large enough for the selected points.
Lemma~\ref{box} bounds singleton terms after summing all residues, and
its mass bound suffices for the rest. Thus
\[
 M_b/X\ll \exp((a_0+o(1))h^2)
          \big(b^bN^{-b/2}+X^{-.20}\big),
 \quad a_0=410\ (W),\quad 420\ (Y),
\]
Here $A^{3/2}\le e^{240h^2}$ and $B\le e^{160h^2}$.
The corresponding label exponents are $170$ and $260$, respectively.
The factors $L$ and $\exp(O(\sqrt h))$ are absorbed in $\exp(o(h^2))$.

\subsection{Two sources}
Take $b=80h$. Group by $\theta,z,z'$ and retain the exact equation
\[
 z^2(u^2-Bv^2)-\ell z'^2(x^2-Ay^2)=kz^2z'^2 .
\]
Use Lemma~\ref{quad} with a nonnegative smooth product majorant,
at least one on the unit box, $P_0\asymp\sqrt{CX}$ large enough and
$D\ll C^2$. The right side is nonzero and $O(XC^2)$.
Here $R\le X^{.0064}$ is prime to twice the right side and all coefficients.
For a singleton prime and fixed nonzero norm residues the first split
coordinates run independently over the units even if $A=B$.
The relation fixes only the norms. Thus the common term in
Lemma~\ref{quad} cancels. There are at most $2^bR^3$ compatible
classes by fixing three coordinates prime by prime. More explicitly,
let $F$ denote the left side of the equation, $b_0=kz^2z'^2$ and
$\Psi$ the product of the $b$ factors in one term. Then
\[
 \sum_{F(\xi)=b_0}w(\xi/P_0)\Psi(\xi)
 =H_0\sum_{\substack{\lambda\bmod R\\ F(\lambda)=b_0\bmod R}}\Psi(\lambda)
 +O\big(2^bR^3D^7 R P_0^{1.51}\big).
\]
The weight is identical for every class. In the first case of the
moment expansion the finite sum is zero. The resulting error is
\[
 \ll 2^b D^7 R^4 P_0^{1.51}\ll X^{.80},
\]
since $7(.00032)+4(.0064)+1.51(.50008)<.80$.
For terms with no singleton use the mass bound at modulus one,
$O(C^5 XL)$. Indeed $D^2P_0^2\ll C^5X$ and
$D^7P_0^{1.51}\ll X^{.80}$. There are $O(C)$ denominator pairs per
$\theta$ and at most $\exp(260h^2)$ choices of $\theta$.
For the second case this gives the exponent $260+6\cdot160=1220$.
For the first case $X^{.80}/X=X^{-.20}$ before summing over groups.
Enlarging the exponent of $e^{h^2}$ to the same $1220$ and weakening
the saving to $.19$ gives a common bound
\[
 M_b/X\ll \exp((1220+o(1))h^2)
                (b^bN^{-b/2}+X^{-.19}).
\]

\subsection{Summing the errors}
Write $b=\beta h$ and let $a_0$ be the exponent outside the
parentheses in the moment bound. Since $\log N=80h+O(\log h)$,
\[
 \log(b^bN^{-b/2})=-40\beta h^2+O(h\log h).
\]
The other term $X^{-\sigma}$ has logarithm at most
$-\sigma h^2/\kappa$, where $\sigma\ge.19$, so
$\sigma/\kappa\ge190000>40\beta$ in every case.
The coefficient of $-h$ in the saving from \eqref{hold}, up to
$o(1)$, is as follows.
\[
\begin{array}{c|r|r|r|r}
 \text{sources}&\beta&a_0&40\beta&(40\beta-a_0)/\beta\\\hline
 W&20&410&800&19.5\\
 Y&20&420&800&19\\
 W,Y&80&1220&3200&24.75
\end{array}
\]
Each direction therefore contributes at most $O(Xe^{-17h})$. This also covers primes dividing the
denominators, since $h/N=\exp(-80h+O(\log h))$.

It remains to convert the full-pool normalization into the original
tuple average. For fixed position, sum the bound over the
$K_{n-1}(\mathcal Q)$ possible ordered lists of other primes and
undo division by $N$. Dividing by the number of tuples costs
\[
 \frac{NK_{n-1}(\mathcal Q)}{K_n(\mathcal Q)}
       =(1+o(1))2^{n-1}
\]
by Lemma~\ref{clique}. Each product $d$ has the same $n!$ orderings.
The remaining factors are at most $2^{2n}$ directions, $n$ steps,
$\exp(O(\sqrt h\log h))$ choices of $t,H$, and at most $2^{3t}$ choices
for $K,D_0$ and the character index $e$ together, since
$|H|=t-1$. The swap costs at most a factor two.
The correction $D_*$ is already counted in the
$\exp(260h^2)$ bound for the labels $\theta$. Normalizing
by $|\cP|$ leaves
\[
 \ll L\exp\big(-17h+3n\log 2+O(\sqrt h\log h)\big)
 \ll_D L^{-D}
\]
for every fixed $D$, as $n=2h$ and $h\asymp\sqrt L$.
This proves the proposition.
\end{proof}

%% file: orders.tex
\section{From the blocks to the group law}\label{blocks}
\subsection{The mixed rank}
\begin{lemma}\label{mixedrank}
For every fixed admissible $d$, except for $O(Xe^{-c_1\sqrt h})$
integers $p$ in the ambient interval, $|I|,|J|=h+O(h^{3/4})$ and
the mixed block on retained rows has rank at least $h/20$, for an
absolute $c_1>0$ (the implied constant can depend on the fixed data).
\end{lemma}
\begin{proof}
First allow formal columns at every $q\in J$. The constant
in Lemma~\ref{cross} is a product of Hilbert symbols linear in the
target squareclass. Thus the formula defines an array on $I\times J$
whose restriction to $Y$ is the actual mixed block. This construction
makes no assertion of local solubility for individual formal columns.
Restriction costs at most $t-1\le\sqrt h$ in rank.

Work first with complete residues of $p$ modulo $d$. The residues at
different primes are independent. At each $a\mid d$, $P/S$ is a
uniform linear coordinate. A common position requires $P/S=u^2$,
$u\ne0,\pm1$, with $\chi_a(1-u^2)=1$. Since
$\sum_u\chi_a(1-u^2)=-1$, its probability is $1/4+O(1/a)$.
On this event the variable diagonal sign is $\chi_a(z_0)\chi_a(u-1)$.
Its conditional mean is $O(1/a)$, as
\[
 \sum_{u\ne0,\pm1}\chi_a(u-1)\frac{1+\chi_a(1-u^2)}2
 =\frac12\sum_{u\ne0,\pm1}(\chi_a(u-1)+\chi_a(1+u))=O(1).
\]
Hence conditional on $I,J$ the common diagonal bits remain independent
with both probabilities at least $.49$ for large $X$. No conditioning
on the individual $f_q$ is made here.

The elementary exponential bound for independent Bernoulli sums gives
the stated sizes and at least $h/4$ common positions outside
$O(e^{-c_1\sqrt h})$ of the residues. Enlarge a nonsingular principal
minor on the common positions, starting empty and accepting a position
only if nonsingularity persists. The determinant is affine in the new
diagonal bit with coefficient one. Successes therefore dominate
$\mathrm{Bin}(\lfloor h/4\rfloor,.49)$ by sequential coupling, giving
at least $h/16$ successes outside an exponentially small fraction.
Each residue lifts to $O(X/d+1)$ integers. This proves the assertion
before imposing the prime restriction and so suffices after it.
\end{proof}

\subsection{The alternating transition}
Let $K_r(j)$ denote the nullity probability in Theorem~\ref{law}.
For $r-j=2k\ge0$,
\begin{equation}\label{kernel}
 K_r(j)=2^{-j(j-1)/2}D_r/(D_j F_k),
\end{equation}
and otherwise it is zero. Indeed choose the radical in
$2^{j(r-j)}D_r/(D_jD_{r-j})$ ways. On the quotient there are
$|\mathrm{GL}_{2k}(2)|/|\mathrm{Sp}_{2k}(2)|
=2^{k(2k-1)}D_{2k}/F_k$ nondegenerate forms by counting symplectic
bases. Divide by $2^{r(r-1)/2}$.
In particular, with $\pi_b(j)=2\mu(j)\ind_{j\equiv b\bmod2}$,
\[
 \sum_j|K_r(j)-\pi_{r\bmod2}(j)|\ll 2^{-r/2}.
\]
For $j\le r/2$ compare products using $D_\infty/F_\infty=\rho$
and $F_k/F_\infty=1+O(2^{-2k})$. For the rest sum the uniform
bound $O(2^{-j(j-1)/2})$. Thus both $\pi_b$ are probability measures.

Apply Proposition~\ref{replaceprop} on the rows satisfying
Lemma~\ref{mixedrank}. Given the data, let the block
sizes be $a,b$, the fixed mixed matrix $Q$, and the independent
alternating blocks $U,V$. A fixed nonzero vector is killed by $U$
with probability $2^{1-a}$ by change of basis. Thus $H=\ker U$
meets $\ker Q^t$ nontrivially with probability at most
$2^{1-\rk Q}$, and $\E|H|\le3$. Outside this event and one of
probability $\le3\cdot2^{-b/2}$, $\dim H\le b/2$.
Choose a complement $H'$ to $H$ using only $U$. In adapted bases
write $U'=U|_{H'}$ and split the rows of $Q$ into $Q_H,Q_{H'}$.
Since $U'$ is nonsingular, a vector $(s,x',y)$ in the three spaces
lies in the radical precisely when
\[
 Q_H y=0,\qquad x'=(U')^{-1}Q_{H'}y,\qquad Q_H^t s+V'y=0,
 \qquad V'=V+Q_{H'}^t(U')^{-1}Q_{H'} .
\]
Put $K=\ker Q_H$. The map $Q_H^t$ is injective with image the
annihilator of $K$. Thus the last equation has a unique solution
$s$ exactly when $y$ lies in the radical of $V'|_K$.
Projection to $y$ identifies the two radicals.
The inverse of a nonsingular alternating matrix is alternating
by congruence. Given $U,Q$, the translation from $V$ to $V'$
therefore preserves the uniform law. Restriction onto the alternating
forms on $K$ is surjective by extension of a basis.
The restriction is uniform alternating of size $b-\dim H\ge b/2$,
of the same parity as $r=a+b$. By \eqref{kernel} its nullity law
differs negligibly from $K_r$ for the sizes above.

\subsection{Removing the residue conditions}
Write $B_d(x)=\sum_{q\mid d}(\ind_{(x/q)=1}+
\ind_{((\ell x+k)/q)=1})$ and $r'=\max(0,B_d(x)-t+1)$.
After the preceding steps the test in \eqref{weighted} may be replaced
at negligible cost by
$V_{d,t}(x)=\sum_j K_{r'}(j)u(t,r',j)$ at $x=p$.
Indeed $r'=r$ on retained rows and all exceptions have negligible
mass. The new function is defined everywhere modulo $d$.

Let $\overline V_{d,t}$ be its complete mean and put
$U_{d,t}=V_{d,t}-\overline V_{d,t}$. For $T_0=\max t\ll L$,
Cauchy followed by enlargement to an interval containing $\cP$ gives
\begin{align*}
 |\E_{p,d}a(p)w(d)U_{d,t(p)}(p)|^2
 &\le|\cP|^{-1}\sum_{t\le T_0}\sum_{x\ {\rm in\ interval}}
           |\E_d w(d)U_{d,t}(x)|^2\\
 &\ll LT_0\big(\PP((d,d')>1)+C^2/X\big)
\end{align*}
for independent $d,d'$. Coprime pairs give zero over a full period
by CRT and cost $O(C^2)$ at the boundary. The other pairs cost $O(X)$.
By deleting one prime in an ordered tuple, the overlap probability is
at most $n^2K_{n-1}(\mathcal Q)/K_n(\mathcal Q)\ll e^{-77h}$.

At a single prime the two characters have zero means, at most two
exceptional zeros, and product sum $-\chi_q(\ell)$ by the substitution
$k/x$ for $x\ne0$. The two indicators therefore differ in total variation
from two independent fair bits by $O(1/q)$. CRT gives total cost
$O(n/Z)$, proving \eqref{weighted} and Theorem~\ref{law}.

\begin{cor}\label{large}
Under the hypotheses of Theorem~\ref{law}, for every fixed $D>0$,
\[
 \PP\big(\rk E(\Q)=0,\ \Sh(E/\Q)[2^\infty]\simeq C_2^r,\
             |r-2h|\le4h^{3/4}\big)=\rho/2+O_D(L^{-D}).
\]
\end{cor}
\begin{proof}
By Section~2 the test is $j=0$ together with the indicated range.
Apply \eqref{weighted} with both weights one. Discard $t>\sqrt h$
by Lemma~\ref{clique}. The binomial variable lies within $h^{3/4}$
of $2h$ except with probability $O(\exp(-\sqrt h/2))$ by Hoeffding's
inequality. Before truncation its parity is fair for each $t$, by
the binomial theorem. Hence $R$ in the indicated range is even with
mass $1/2$ up to negligible error. There $K_R(0)$ equals
$\rho+O(2^{-R/2})$ for even $R$ and vanishes for odd $R$.
\end{proof}

\section{Conditioning on the order}\label{condition}
\begin{theorem}\label{localorder}
Theorem~\ref{intro} holds throughout the setting of Theorem~\ref{law}.
One may restrict to arbitrary rectangles $\cP'\times\D'$ of respective
relative sizes at least $L^{-u},L^{-v}$ for fixed $u,v\ge0$.
For each such rectangle fixed in advance, one may also fix all but an
$O_D(L^{-D})$ fraction of either side and average over the other side,
for any fixed $D$. The exceptional set may depend on the rectangle.
Constants may depend also on $u,v,D$.
\end{theorem}
\begin{proof}
Test \eqref{weighted} with subset indicators, paying $L^{u+v}$.
This gives negligible total variation error for $(t,r,j)$ relative
to the model with the actual distribution of $t$ on $\cP'$.
For the assertion with one side fixed, take each singleton event and
multiply the indicator of that side by the sign of its conditional
discrepancy. This bounds its mean absolute discrepancy. There are only
$O(L(4h+1)^2)$ possible model triples and one complementary event.
Sum and apply Markov. When $p$ is fixed use its actual $t$, and when
$d$ is fixed mix over $\cP'$.

Put $x=2m$ and $b_h(u)=2^{-4h}\binom{4h}u$, interpreted as zero
outside the range. The fraction with $t>(\log h)^2$ is
$O(L^{2+u}2^{-(\log h)^2})$ by the divisor estimate above. Discard
these primes also in the fixed-prime assertion. In the model the
joint mass at order $4^{m+1}$ and $j\le\log h$ is
\[
 b_h(x-j+t-1)K_{x-j}(j).
\]
Indeed $R=x-j>0$ and the parity restriction holds automatically.
Consequently the second factor is $2\mu(j)(1+O(2^{-c_2 h}))$ for
some $c_2>0$. This factor of two accounts for the spacing of the orders.

For integer $|y|\le(A_0+2)\sqrt{h\log h}$, Stirling's formula gives
\[
 \log\frac{b_h(2h+y)}{g_h(2h+y)}
 =O(h^{-1}+y^2/h^2+y^4/h^3)=O_{A_0}((\log h)^2/h).
\]
The odd powers in the entropy expansion cancel by symmetry.
For $z=x+t-1$ the logarithm of $g_h(z-j)/g_h(z)$ is bounded in
absolute value by $j|z-2h|/h+j^2/(2h)\ll_{A_0}(\log h)^{3/2}/\sqrt h$.
The corresponding shift from $x$ to $z$ costs $O(\eps_h)$.
The sum for $j>\log h$ is negligible by \eqref{kernel}. For any set
$U$ of nonnegative integers we obtain
\begin{equation}\label{shift}
 \PP(\#S_4=4^{m+1},j\in U)=2\E_t g_h(x+t-1)
 \left(\mu(U)+O\left((\log h)^{3/2}/\sqrt h\right)\right).
\end{equation}
Here $\E_t$ uses the empirical distribution of $\omega(N_p)$ on
$\cP'$ both for a rectangle and for fixed $d$. For fixed $p$ it evaluates at
$t=\omega(N_p)$. The discarded tails and
the absolute transfer errors are absorbed since $g_h(x)\gg
h^{-(1+A_0^2)/2}$ and the shifted mean is comparable to it.
Taking all $U$ together gives the conditional total variation estimate
after division by the mass of the order. Replacing the shifted mean by
$g_h(x)(1+O(\eps_h))$ yields the stated simpler version. Taking
$U=\{0\}$ gives the arithmetic conclusion by Section~2.
\end{proof}

In contrast, given $r=2m$ in the same window the model law is $K_{2m}$,
and the conditioning mass is $\asymp g_h(2m)$ by the same calculation.
Thus the elementary abelian probability tends to $\rho$ in this case.
The estimates are asymptotic. Even the displayed function $\eps_h$
first falls below one on its decreasing branch at $h=332106$, and
we have not made the implied constants explicit.

%% file: natural.tex
\section{Comparison with twists in integer order}\label{natural}
Fix an elliptic curve $A/\Q$ with full rational two-torsion and no
rational cyclic four-isogeny. In this section let $\PP_H$ count all
integers $0<|d|\le H$ uniformly, or all squarefree integers in this
range uniformly, with both signs. Write $E=A^d$, $L_3=\log\log\log H$.
We first record explicitly the change of ordering in Smith's theorems.

We use Smith's distribution theorems as inputs. The quantitative
estimate comes from \cite[Theorem 2.14]{S2} at fixed local characters.
We use \cite[Theorem 1.5]{S1} only to identify the limiting weights
of the two parities after changing the ordering.

\begin{prop}\label{smith}
Under either convention the law of the sequence of pure ranks
$(r_2,r_4,\ldots)$ of \cite[\S1.1]{S1} differs in total variation
by $O_A(\exp(-c_A\sqrt{L_3}))$ from the Markov law with initial
distribution $\mu$ and transitions $K_r$, for some $c_A>0$.
\end{prop}
\begin{proof}
\emph{Local conditions and favored twists.}
Use $N=A[2^\infty]$ with the local conditions of
\cite[Example 4.4]{S1}. Fix a set $V_0$ containing infinity, two
and all bad primes, with finite prime product $B$. By
\cite[Definitions 2.2, 2.4 and 2.7]{S2} every quadratic character is
admissible and favored. Indeed for any submodule $T\subset N[2]$
each denominator in the Tamagawa ratio is four and $(N/T)[2]$
has just four geometric points.

\emph{The alternating case.}
For the other requirements of
\cite[Case 2.13]{S2} use \cite[\S3.1, Example 3.1]{S2}.
The principal polarization supplies the alternating structure.
The universal element condition follows also from trivial action
on $N[2]$, since a homomorphism vanishing on every cyclic subgroup
is zero. The absence of a rational cyclic four-isogeny gives the
uncofavored condition on submodules, and the extra automorphism
would require a rational solution of $z_0^2+z_1^2=-1$.

\emph{Parity and the path law.}
The parity map of \cite[(2.4)]{S2} vanishes because each fixed
space has dimension two. Each local squareclass is open in $\Q_v^\times$. Weak approximation
therefore realizes any tuple of quadratic characters at the finitely
many places in $V_0$ by a rational squareclass. This verifies the
global representability in \cite[Definition 2.10]{S2}. For each such tuple $\lambda$ the parity $b_\lambda$ is fixed. Write $P_b$
for the chain starting from $\pi_b$ of Section~\ref{blocks}.
By \cite[Theorem 2.14]{S2} the law at fixed $\lambda$, with product
of ramified primes outside $V_0$ at most $Y$, differs from
$P_{b_\lambda}$ by $O_A(\exp(-c\sqrt{\log\log\log Y}))$ in total
variation. Indeed the bound there sums the absolute errors over
all nonincreasing paths. There are only finitely many tuples.

\emph{Integer ordering.}

Write uniquely $d=\sigma a n u^2$ with $\sigma=\pm1$, $a\mid B$,
$n>0$ squarefree prime to $B$ and $u>0$ unrestricted. Smith's height
is exactly $n$. The tuple determines the sign and $a$ by valuation
parities. The remaining unit tests select a union $R_\lambda$ of
reduced classes of $n$ modulo $M_0=8\prod_{l\mid B,\ l>2}l$, with
$l$ prime. For each allowed $n$ there is one character, represented
by $\sigma an$. By the squarefree sieve their number up to $Y$ is
\[
 c_\lambda Y+O_A(\sqrt Y),\qquad
 c_\lambda=\frac{|R_\lambda|}{M_0}\prod_{l\nmid M_0}(1-l^{-2})
\]
with product over primes. Indeed sum the M\"obius formula over square
divisors $e^2$ with $e\le\sqrt Y$, $(e,M_0)=1$, at rounding cost
$O_A(1)$ each. Thus the tuple counts for squarefree integers and for
all integers are respectively
\[
 c_\lambda H/a+O_A(\sqrt H),\qquad
 \zeta(2)c_\lambda H/a+O_A(\sqrt H\log(2H)),
\]
the latter by summing at $Y=H/(au^2)$. Both yield the same limiting
weights $\alpha_\lambda$ proportional to $c_\lambda/a$.

For all integers the fraction with $u>H^{1/4}$ is $O(H^{-1/4})$ by
summing $O(H/u^2)$. Else $Y\ge\sqrt H/B$, so averaging the errors
with the actual cell weights preserves the claimed rate, reducing
$c_A$ if necessary. This also covers $u=1$ for squarefree sampling.
Both laws are thus within the stated error of
$\beta P_0+(1-\beta)P_1$, with $\beta=\sum_{b_\lambda=0}\alpha_\lambda$
independent of $H$. To identify this constant use only the all-zero
path of \cite[Theorem 1.5 under Assumption 1.1(3)]{S1} for all signed integers.
Its limiting mass is $\mu(0)$, whereas the mixture gives
$2\beta\mu(0)$. Hence $\beta=1/2$ for both conventions.
No rate has been inferred from the qualitative limit.
\end{proof}

\begin{theorem}\label{separation}
There is a $\delta_A>0$ such that for $0\le m\le\delta_A L_3^{1/4}$
and sufficiently large $H$, the event $B_m=\{\#S_4=4^{m+1}\}$
is nonempty. Conditional on it, write the group as
$C_2^{2+2k}\oplus C_4^{m-k}$. The law of $k$ differs in total variation
from the normalization of the weights
\[
 w_m(k)=\frac{2^{-k^2}}{D_{m-k}F_k}\qquad(0\le k\le m)
\]
by $O_A(2^{m(m-1)}\exp(-c_A\sqrt{L_3}))$.
Under either integer sampling convention the conditional elementary abelian probability
is $\asymp 2^{-m^2}$ uniformly in this range.

Compare this conditional law of the group with that in
Theorem~\ref{localorder} at the same order, with
$|2m-2h|\le A_0\sqrt{h\log h}$. If $V$ is their total variation
distance, then
\[
 0\le1-V\ll 2^{-m^2/16}+2^{m(m-1)}e^{-c_A\sqrt{L_3}}+\eps_h .
\]
In particular $V\to1$ as $X,H\to\infty$ under both size restrictions.
\end{theorem}
\begin{proof}
Twisting acts on four-torsion by scalar signs, so the absence of
a stable cyclic subgroup of order four persists. In particular there
are no rational points of order four. Section~2 gives $r=r_2$ and
$j=r_4$ in Smith's convention. For the latter equality the torsion
image in $S_4$ maps isomorphically to $T$ under $\pi$ and hence
meets $2S_4$ trivially. On $B_m$, $r+j=2m$, so $r=m+k,j=m-k$.
By \eqref{kernel} the joint model mass is
\[
 \mu(m+k)K_{m+k}(m-k)=(\rho/2)2^{-m(m-1)}w_m(k).
\]
The normalizing sum lies between one and
$\sum_{k\ge0}2^{-k^2}/(D_\infty F_\infty)$. In particular the model
mass $p_m$ of $B_m$ is comparable to $2^{-m(m-1)}$.
If the absolute total variation error is $E<p_m$, changing first
the denominator and then the numerator of any conditional probability
costs at most $2E/p_m$. Apply Proposition~\ref{smith}, taking
$\delta_A^2\log 2<c_A/4$. Even at $k=m$ the relative error is
$O_A(2^{2m^2-m}e^{-c_A\sqrt{L_3}})=o(1)$.

Finally the event $j\le m/2$ implies $k\ge m/2$ and hence has
probability $O(2^{-m^2/16})$ under the normalized weights.
Under $\mu$ its complement has the same upper bound, by summing
$O(2^{-j(j-1)/2})$. Applying both total variation estimates to this
event proves the inequality.
\end{proof}

In particular, as $m$ tends to infinity in the permitted range, $m-j$
converges in total variation to the law with weights proportional to
$2^{-k^2}/F_k$ on nonnegative integers. Indeed $D_{m-k}$ tends to
$D_\infty$ for fixed $k$, and the summable majorant used above applies
after extending the weights by zero for $k>m$.

For example, $L_3=h^5$ eventually covers the entire central window.
At the sparse twists' own height bound $H=\exp(160h^2)$ we would
have $L_3=O(\log\log h)$, far outside this comparison. The constants
on the natural-order side also depend on a fixed curve. The theorem
compares different sampling regimes and makes no equal-height assertion.

%% file: references.tex
\clearpage
\section*{Acknowledgments and research process}
AI systems, including OpenAI Codex and Anthropic Claude, contributed to
the mathematical development, drafting and checks of this work. AI
reviews of component arguments and finite computations were used in
preparing the manuscript. No numerical test is used as a proof step.

\section*{Lean companion}
The \href{https://github.com/Tom-MengTong/lean-math-papers/tree/925bf42e7b468df1598aab43987a6668b6b6a594/papers/four-selmer-prescribed-order}{Lean 4 proofs and build instructions}
are in \texttt{Tom-MengTong/lean-math-papers}, commit \texttt{925bf42e}.
They cover the sparse families of Sections~1--9 under the stated
hypotheses, including (L) where required. The formalization uses a
cup-product pairing and proves that its radical is the image of
the four-Selmer group. It does not compare this construction with
a separate definition of the classical pairing on the Tate--Shafarevich
group. For Section~10 the code assumes the fixed-curve specialization
of \cite[Theorem~2.14]{S2}. The identification of this input with
Smith's theorem is made on paper. The code derives the parity weights
by a reflection argument. An independent AI reviewer rebuilt all 1,138
modules in a clean environment and replayed them through the Lean kernel.

We thank the mathlib and Tau Ceti contributors, DINGCHUAN-ZHENG
for the formalization of Heath-Brown's quadratic large sieve,
Charlie Dorsey for the Weil Bounds Toolkit, and Jonas Whidden for
the Bombieri--Vinogradov formalization. We also thank the contributors
to Prime Number Theorem and More, Robin1984 and LeanArchitect.
The companion records the versions and our adaptations.